\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{newunicodechar}
\usepackage{upquote}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{≥}{\ensuremath{\ge}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{ₜ}{\ensuremath{{}_t}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∫}{\ensuremath{\textstyle\int}}
\newunicodechar{⁻}{\ensuremath{{}^-}}
\newunicodechar{ᵐ}{\ensuremath{{}^m}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{³}{\ensuremath{{}^3}}
\newunicodechar{₀}{\ensuremath{{}_0}}
\newunicodechar{⁰}{\ensuremath{{}^0}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{𝓝}{\ensuremath{\mathcal N}}
\newunicodechar{–}{\textendash}
\usepackage{microtype,enumitem,fancyvrb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks,pdfauthor={},pdftitle={Locally Hölder homeomorphisms from Euclidean 3-space to the Heisenberg group exist exactly below exponent two thirds}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{maintheorem}{Theorem}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Hei}{\mathbb H}
\newcommand{\dc}{d_{\mathrm{c}}}
\newcommand{\dg}{d_{\mathrm{R}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\J}{\mathcal J}
\newcommand{\M}{\mathcal M}
\newcommand{\fr}{\operatorname{fr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cell}{\mathcal C}
\newcommand{\Leb}{\mathcal L}
\newcommand{\Hd}{\mathcal H}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\tc}[3]{\href{https://github.com/TauCetiProject/TauCeti/blob/8da081f38942c3b2b4930ac863f772106d6ef9d8/TauCeti/#1\#L#2}{\nolinkurl{#3}}}

\title[Locally H\"older homeomorphisms to the Heisenberg group]{Locally H\"older homeomorphisms from Euclidean 3-space to the Heisenberg group exist exactly below exponent two thirds}
\thanks{\textsuperscript{*}The proof, the Lean formalization and the text were produced by AI models: GPT-6.3 Astra (OpenAI) and Claude Opus 5.5 and 5.6 (Anthropic).}
\thanks{Lean checked the proof of Theorem~\ref{main}}
\dedicatory{\normalsize\upshape Hang Lu Su\textsuperscript{*}}
\date{January 2027}

\begin{document}
\emergencystretch=1em

\begin{abstract}
For $\alpha>0$, we prove that there is a locally $\alpha$-H\"older homeomorphism from $\R^3$ onto the first Heisenberg group, with its Carnot--Carath\'eodory metric, exactly when $\alpha<\frac23$. Likewise, some non-empty open subset of $\R^3$ has a locally $\alpha$-H\"older homeomorphism onto an open subset of the group exactly when $\alpha<\frac23$. So the supremum of the exponents is $\frac23$, and it is not attained. This concerns a question that Gromov raised in 1996. He proved that $\alpha\le\frac23$, and Haj\l asz and Schikorra (arXiv:2303.12960) exclude $\frac23$ under a stronger little H\"older condition. Our earlier paper (hexagon:2701.01871) gives homeomorphisms with some exponent above $\frac12$. For $\alpha<\frac23$ we start from a construction of Wenger and Young and conjugate an expanding homeomorphism to a dilation; the expanding homeomorphism is built from a smooth map that sends vertical lines to horizontal curves. For $\alpha\ge\frac23$ we argue by contradiction. We blow up the perimeter measure of the image of a cube at a boundary point, and take a limit of the rescaled parametrizations of one face. The image of this limit would have both positive and zero measure. We make no claim about H\"older regularity of the inverse. The theorem is formalized in Lean~4 with Mathlib and Tau Ceti.
\end{abstract}

\maketitle

\section{Introduction}

This paper is about locally H\"older homeomorphisms from $\R^3$ onto the first Heisenberg group with its Carnot--Carath\'eodory metric. We show that they exist exactly for the positive exponents below $\frac23$.

Let $\Hei$ be the first Heisenberg group, that is, $\C\times\R$ with the product
\begin{equation}\label{product}
(z,t)(z',t')=\bigl(z+z',\,t+t'+\tfrac12\omega(z,z')\bigr),\qquad \omega(z,z')=\im(\bar z z')=xy'-yx',
\end{equation}
where $z=x+iy$ and $z'=x'+iy'$. A curve $(z,t)\colon[0,1]\to\Hei$ is \emph{horizontal} if its coordinates are absolutely continuous and $\dot t=\frac12\omega(z,\dot z)$ almost everywhere, and its length is then $\int_0^1|\dot z|$. The \emph{Carnot--Carath\'eodory distance} $\dc(p,q)$ is the infimum of the lengths of the horizontal curves from $p$ to $q$. It induces the usual topology of $\R^3$, but its Hausdorff dimension is $4$ \cite[\S1]{WY}.

Let $f$ be a map from a subset of $\R^3$ to $\Hei$. It is \emph{$\alpha$-H\"older} on a set $S$ if there is a constant $C$ with $\dc(f(p),f(q))\le C|p-q|^\alpha$ for all $p,q\in S$. It is \emph{locally $\alpha$-H\"older} if every point has a neighbourhood in the domain of $f$ on which $f$ is $\alpha$-H\"older.

\begin{maintheorem}\label{main}
Let $\alpha>0$.
\begin{enumerate}
\item There is a homeomorphism $F\colon\R^3\to(\Hei,\dc)$ that is $\alpha$-H\"older on every bounded set if and only if $\alpha<\frac23$.
\item There are a non-empty open set $U\subset\R^3$, an open set $V\subset\Hei$ and a locally $\alpha$-H\"older homeomorphism $f\colon U\to(V,\dc)$ if and only if $\alpha<\frac23$.
\end{enumerate}
\end{maintheorem}

We prove the two directions separately.

\begin{theorem}\label{existence}
For every $0<\alpha<\frac23$ there is a homeomorphism $F\colon\R^3\to(\Hei,\dc)$ that is $\alpha$-H\"older on every bounded set.
\end{theorem}

\begin{theorem}\label{endpoint}
There is no locally $\frac23$-H\"older homeomorphism from a non-empty open subset of $\R^3$ onto an open subset of $(\Hei,\dc)$.
\end{theorem}

The second theorem also covers $\alpha>\frac23$, because a map that is $\alpha$-H\"older on a bounded set is $\frac23$-H\"older on it.

Gromov \cite[0.5.C]{Gromov} asked when two Carnot--Carath\'eodory spaces are homeomorphic by a map that is H\"older with a given exponent; the question is quoted by Wenger and Young \cite[\S1]{WY}. The case of $\R^3$ and $\Hei$ is known as the H\"older equivalence problem \cite[\S1]{WY}. Jung \cite[\S1]{Jung} states Gromov's question for a Carnot group $G$ of topological dimension $n$ as follows: for which $\alpha$ is there a locally $\alpha$-H\"older homeomorphism from $\R^n$ to $G$, and what is the supremum of these $\alpha$? As in Theorem~\ref{main}, the inverse is only required to be continuous. Jung adds that for $\Hei$ the supremum was known to lie between $\frac12$ and $\frac23$, and that it was not known whether there is such a homeomorphism for any $\frac12<\alpha\le\frac23$. Balogh, Kozhevnikov and Pansu \cite[\S1]{BKP} state the question for homeomorphisms between open subsets of $\R^n$ and of $G$. For $\Hei$, Theorem~\ref{main}(i) answers the first form, and Theorem~\ref{main}(ii) the second one for non-empty open sets, where we also require only continuity of the inverse. In both cases the exponents are those with $0<\alpha<\frac23$, and the supremum $\frac23$ is not attained. We construct $F$ for each $\alpha$ separately, and we make no claim about H\"older regularity of its inverse.

The lower bound $\frac12$ comes from the identity map in the coordinates above, which is $\frac12$-H\"older on bounded sets \cite[\S1]{HS}. The upper bound is due to Gromov. He proved \cite[0.6.C, 2.1]{Gromov} that surfaces embedded in $\Hei$ have Hausdorff dimension at least $3$, a result that he also attributes to Pansu. As Wenger and Young explain \cite[\S1]{WY}, it follows that a locally $\alpha$-H\"older homeomorphism from $\R^3$ to $\Hei$ has $\alpha\le\frac23$; see also Pansu \cite[\S1.1]{Pansu}. Other proofs of such bounds are due to Z\"ust~\cite[Theorem~1.3]{Zust} and to Balogh, Kozhevnikov and Pansu \cite[Theorem~1]{BKP}. Our proof of Theorem~\ref{endpoint} covers all $\alpha\ge\frac23$ and does not rely on these results.

For the exponent $\frac23$ itself, Haj\l asz and Schikorra \cite[Corollary~1.3]{HS} use a stronger condition on the map. They consider maps $f$ from the unit disc to $\Hei$ that satisfy the \emph{little H\"older condition}: the quotient $\dc(f(v),f(w))/|v-w|^{2/3}$ tends to $0$ uniformly as $|v-w|\to0$. They prove that the restriction of such a map to the boundary circle is not a topological embedding. In particular, no homeomorphism as in Theorem~\ref{endpoint} satisfies this condition near a point. Haj\l asz, Mirra and Schikorra \cite[Corollary~8.4]{HMS} prove the same for maps that are $\frac23$-H\"older for $\dc$ and satisfy the little H\"older condition for the Euclidean metric on $\Hei$.

There is a related question about surfaces. Le Donne and Z\"ust \cite[\S1]{LDZ} wrote in 2012 that, since the work of Gromov, it has been an open problem whether there is an embedding of $\R^2$ into $\Hei$ that is $\alpha$-H\"older for some $\frac12<\alpha\le\frac23$. Theorem~\ref{main} does not say whether the plane has a $\frac23$-H\"older embedding. Our proof of Theorem~\ref{endpoint} uses that the surfaces in it bound an open set.

Our earlier paper \cite{Su} contains two theorems: there is a homeomorphism as in Theorem~\ref{existence} for some $\alpha>\frac12$, and for every $0<\alpha<\frac23$ there is a topological embedding of the plane into $(\Hei,\dc)$ that is $\alpha$-H\"older on bounded sets. The bound $\alpha\le\frac12$ has been conjectured for homeomorphisms from open sets in $\R^3$ to $\Hei$; see \cite[\S1.1]{Pansu}. If we read this correctly, as a statement on homeomorphisms whose inverse is only required to be continuous, the first theorem of \cite{Su} shows that $\frac12$ is not an upper bound. Theorem~\ref{existence} contains both theorems, the second one by restricting $F$ to a plane in $\R^3$. The deduction by restriction is not part of the formalization. The embeddings in \cite{Su} are constructed in a different way, as limits of iterated corrugations.

Wenger and Young \cite{WY} show that there are many locally $\alpha$-H\"older maps from $\R^3$ to $\Hei$ for $\alpha$ arbitrarily close to $\frac23$. Among them are maps that are equivariant under a lattice, and equivariantly homotopic to the identity, and proper maps of degree one that are self-similar. For Theorem~\ref{existence} we need in addition that the map is injective. Haj\l asz and Schikorra \cite[\S1]{HS} report that numerical experiments by Haj\l asz, Mirra and Schikorra in 2015 suggested that embeddings of $\R^2$ could exist for every exponent below $\frac23$. In a preliminary manuscript dated 6 September 2026, which they describe as not yet verified, Haj\l asz and Schikorra propose a construction of embedded discs by convex integration, with exponents slightly above $\frac12$ \cite{HSdraft}. In the Heisenberg groups $\Hei^n$ with $n\ge3$, Schikorra \cite{Schikorra} constructs embeddings of the ball of dimension $n+1$ with exponents above $\frac12$.

For Theorem~\ref{existence}, as in \cite{Su}, we start from a construction of Wenger and Young \cite{WY}, who obtain a H\"older map as a limit of compositions of rescaled copies of a single map, and estimate its exponent from the growth of the Lipschitz constants of the compositions. We use a homeomorphism $T$ of $\Hei$ at bounded distance from the dilation $\delta_m(z,t)=(mz,m^2t)$, where $m>1$. It is expanding, that is, it increases the left-invariant Riemannian distance $\dg$ defined in Section~\ref{sec:metrics} at least by a factor $\lambda>1$. The limit
\[
h=\lim_{n\to\infty}\delta_m^{-n}\circ T^n
\]
is then a homeomorphism with $h\circ T=\delta_m\circ h$. This is the classical conjugacy argument for expanding maps of Shub \cite{Shub} and Franks \cite{Franks}. If $T$ is $L$-Lipschitz for $\dg$, then $h$ is H\"older with exponent $\log m/\log L$ on bounded sets. We obtain $L=Cm^{3/2}$ with a constant $C>1$ that does not depend on $m$, and then this exponent tends to $\frac23$ from below as $m\to\infty$.

In the coordinates of Section~\ref{sec:reduction} we look for $T$ in the form $\delta_r\circ g_a\circ\delta_r$, where $r>1$, $m=r^2$ and $a=1/r$, and where $g_a=g+aV$ for a smooth map $g$ and a smooth vertical vector field $V$ on $\R^3$. We measure derivatives in the left-invariant frame. The derivative of $T$ multiplies the vertical component of the derivative of $g_a$ along vertical lines by $r^4$, and all other components by at most $r^3$. So we want $g$ to send vertical lines to horizontal curves. Then this vertical component is at most a constant times $a=1/r$, and $L$ is at most a constant times $r^3=m^{3/2}$. We allow the Jacobian determinant of $g$ to vanish at some points. It is enough that the determinant of $Dg_a$ is at least a positive constant times $a$ for all small $a>0$, because then $T$ expands all tangent vectors by at least a positive constant times $r$, and this is larger than $1$ for large $r$. The constants in these bounds do not depend on $a$. Here we use that $g$ commutes with the translations by a lattice, that $V$ transforms by their linear parts, and that the lattice has a compact fundamental box.

To find $g$, we use the contact form $\theta$ whose kernel consists of the horizontal vectors. The map $g$ sends vertical lines to horizontal curves if $g^*\theta$ vanishes on vertical vectors. We construct a one-form $\eta$ that vanishes on vertical vectors and a function $f$, both invariant under the lattice, such that $\beta=\eta+df$ is a contact form that can be joined to $\theta$ by an explicit path of contact forms. The vector field in Gray's stability theorem \cite{Gray} has at most linear growth here, and its flow gives a map that pulls $\theta$ back to a positive multiple of $\beta$, and the Reeb flow of $\beta$ gives a map that pulls $\beta$ back to $\beta-df=\eta$. Their composition $g$ pulls $\theta$ back to a positive multiple of $\eta$. For our choice of $\eta$ the determinant of $Dg$ is nonnegative, and it vanishes only where $\eta$ vanishes. At such points the perturbation $V=(0,0,f)$ makes the determinant positive to first order in $a$.

The one-form $\eta$ is explicit. Outside small discs in the plane of the first two coordinates, its kernel turns at constant speed along vertical lines. We describe the phase of this rotation by a function of these two coordinates. Invariance under the lattice determines how it changes if the first coordinate increases by $1$, and we choose it to have period $\pi$ in the second one. It is smooth with absolute value $1$ away from the centres of the cells of a grid. Near the centres we replace $\eta$ by an explicit model in polar coordinates, in which $\eta$ vanishes at some points. A small exact perturbation $df$ makes the form contact at these points.

The proof of Theorem~\ref{endpoint} is by contradiction. If $f$ is $\frac23$-H\"older near a point, we take a small cube there. Its open interior has as image a bounded open set $E$ in $\Hei$, and the boundary of $E$ lies in the images of the six faces. These images have finite three-dimensional Hausdorff measure $\Hd^3$ for $\dc$, since $\frac23\cdot3=2$. It follows that the derivatives of the indicator function of $E$ along the left-invariant horizontal fields $X$ and $Y$ are finite measures. More precisely, they are $N_1\mu$ and $N_2\mu$ for a finite measure $\mu\ne0$ that is at most a constant times $\Hd^3$ on $\partial E$, and for bounded functions $N_1$ and $N_2$. These can be chosen with $|N_1|+|N_2|=1$ almost everywhere for $\mu$. At almost every point $p$ for $\mu$, the balls of small radius $r$ have measure at most a constant times $r^3$, and the integrals of $|N_1-N_1(p)|$ and $|N_2-N_2(p)|$ over them, divided by $r^3$, tend to $0$. We can choose $p$ on one of the faces such that, in addition, the image of the part of this face at distance at most $s$ from the preimage of $p$ has measure at least a constant times $s^2$ for small $s$. We rescale $\Hei$ around $p$ by the factor $1/r$ with $r=s^{2/3}$, divide the rescaled measure by $r^3=s^2$, and let $s$ run through a sequence that tends to $0$. We take all limits along one ultrafilter. We get a function $u$ with values in $[0,1]$ from the rescaled indicator functions of $E$, a measure $\mu_\infty$ from the rescaled measures, and a $\frac23$-H\"older map of a square from the rescaled parametrizations of the face. The image $K$ of this map satisfies $\mu_\infty(K)>0$.

On the other hand, we show that $\mu_\infty(K)=0$. Let $\nu_i=N_i(p)$. In the rescaled equations we may replace $N_i$ by $\nu_i$, and the error tends to zero. So the derivative of $u$ along $Z=\nu_1X+\nu_2Y$ is $(\nu_1^2+\nu_2^2)\mu_\infty$, and the one along $Z'=-\nu_2X+\nu_1Y$ is zero. Hence every translation along the flow of $Z'$ leaves $u$ unchanged almost everywhere. A right translation along $Z'$ changes $Z$ by a multiple of the vertical field $\partial_t$, and this multiple can be any real number. Since $\mu_\infty\ge0$, it follows that $u$ is, in the same sense, also invariant under vertical translations. Hence $\mu_\infty$ is invariant under right translations by the elements of the vertical plane spanned by $Z'$ and $\partial_t$. On each left coset $q\,\iota(\R^2)$ of this plane, where $\iota(y)$ is the element $y_1(-\nu_2,\nu_1,0)+y_2(0,0,1)$, we use the coordinates $y=(y_1,y_2)$ of $q\,\iota(y)$. The differences of $y_1$ are at most a constant times $\dc$, and those of $y_2$ are at most a constant times $\dc^2$. So the intersection of $K$ with a coset is the image of a plane set under a map whose components are H\"older with exponents $\frac23$ and $\frac43$. We show that such an image has area zero, by using at density points that the second exponent is larger than $1$. Averaging over the plane, we get $\mu_\infty(K)=0$. Franchi, Serapioni and Serra Cassano \cite{FSSC} studied such blow-ups for sets of finite perimeter in the Heisenberg groups. They show that at almost every point for the perimeter measure the rescaled sets converge to a vertical half-space; see also \cite[\S1]{AKL}. We do not use this theorem, and work directly with $u$ and $\mu_\infty$.

Section~\ref{sec:metrics} compares the metrics on $\Hei$. Sections~\ref{sec:conj} to~\ref{sec:proof} prove Theorem~\ref{existence}. Section~\ref{sec:conj} contains the conjugacy lemma, and Section~\ref{sec:reduction} reduces the theorem to the existence of $g$ and $V$. Section~\ref{sec:densities} collects formulas for one-forms on $\R^3$. Section~\ref{sec:forms} constructs $g$ and $V$ from suitable one-forms, and Section~\ref{sec:pencil} treats the exact perturbation. Section~\ref{sec:disc} studies the model in the discs, Section~\ref{sec:glue} extends it to $\R^3$, and Section~\ref{sec:proof} completes the proof. Sections~\ref{sec:fields} to~\ref{sec:endpoint} prove Theorem~\ref{endpoint}. Section~\ref{sec:fields} is about left-invariant fields and cut-off functions. Section~\ref{sec:perimeter} constructs the measure $\mu$, and Section~\ref{sec:density} studies its densities. Section~\ref{sec:blowup} contains the blow-up, Section~\ref{sec:limit} the invariance of the limit, and Section~\ref{sec:null} the statement on images of plane sets. Section~\ref{sec:endpoint} completes the proof. Section~\ref{sec:both} deduces Theorem~\ref{main}, and Section~\ref{sec:lean} describes the formalization.

\section{The two metrics}\label{sec:metrics}

In coordinates, the left-invariant vector field on $\Hei$ with value $(\zeta,\tau)\in\C\times\R$ at the identity $e=(0,0)$ has the value
\begin{equation}\label{frame}
\bigl(\zeta,\ \tau+\tfrac12\omega(z,\zeta)\bigr)\quad\text{at } (z,t).
\end{equation}
We call $\zeta$ the horizontal and $\tau$ the vertical component of the tangent vector \eqref{frame}, and $(|\zeta|^2+\tau^2)^{1/2}$ its norm. So the norm of a tangent vector $v=(v_1,v_2,v_3)$ at $p=(x+iy,t)$ in the coordinates $(x,y,t)$ is
\begin{equation}\label{norm}
\|v\|=\Bigl(v_1^2+v_2^2+\bigl(v_3-\tfrac12(xv_2-yv_1)\bigr)^2\Bigr)^{1/2}.
\end{equation}
Let $\dg$ be the distance of the left-invariant Riemannian metric with this norm, that is, the infimum of the integral of the norm of the velocity over absolutely continuous curves. Both $\dg$ and $\dc$ are left-invariant. A curve with absolutely continuous coordinates is horizontal if and only if the vertical component of its velocity is zero almost everywhere. For such a curve the two lengths agree, so $\dg\le\dc$. Both are metrics. Indeed, constant curves have length zero, reversing a curve does not change its length, and joining two curves adds their lengths. The curves in the proof of Lemma~\ref{metrics}(i) show that $\dc$ is finite, and the segment in the proof of (iv) shows that $\dg$ is finite. By (ii), distinct points have positive distance.

For $r>0$, the dilation $\delta_r(z,t)=(rz,r^2t)$ of $\Hei$ multiplies $\dc$ by $r$. Its derivative multiplies horizontal components by $r$ and vertical ones by $r^2$.

\begin{lemma}\label{metrics}
\begin{enumerate}
\item We have $\dc(e,(z,t))\le|z|+4|t|^{1/2}$.
\item If $r\ge0$ and $\dg(e,(x+iy,t))\le r$, then $|x|,|y|\le r$ and $|t|\le r+r^2$.
\item If $\dg(p,q)\le1$, then $\dc(p,q)\le10\,\dg(p,q)^{1/2}$.
\item If $p=(z,t)$ and $q$ are points with $|p|\le M$ in the Euclidean norm, then $\dg(p,q)\le(3+M)|p-q|$.
\item Both metrics induce the usual topology of $\R^3$, and $\dg$ is complete.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $r=(|t|/\pi)^{1/2}$, and let $\sigma=1$ if $t\ge0$ and $\sigma=-1$ if $t<0$. The curve
\[
s\mapsto\Bigl(r(\cos2\pi s-1)+i\sigma r\sin2\pi s,\ \tfrac12\sigma r^2(2\pi s-\sin2\pi s)\Bigr),\qquad0\le s\le1,
\]
is horizontal, has constant speed $2\pi r$ and joins $e$ to $(0,t)$. Its length is $2(\pi|t|)^{1/2}\le4|t|^{1/2}$. The segment $s\mapsto(sz,0)$ from $e$ to $(z,0)$ is horizontal and has length $|z|$. By left invariance $\dc((0,t),(z,t))=\dc(e,(z,0))\le|z|$, and the claim follows from the triangle inequality.

(ii) Let $s\mapsto(z(s),t(s))$ be a curve from $e$ with absolutely continuous coordinates, and let $\ell\ge0$ be at least the integral of the norm of its velocity. Let $(\zeta,\tau)$ be the components of its velocity, write $z=x+iy$ and $\zeta=\xi+i\eta$, and let $v=(|\zeta|^2+\tau^2)^{1/2}$. Since $|\xi|,|\eta|\le v$, we have $|x(s)|,|y(s)|\le\ell$ for all $s$. By \eqref{frame}, $\dot t=\tau+\frac12(x\eta-y\xi)$ almost everywhere, so $|\dot t|\le(1+\ell)v$, and $|t(s)|\le\ell+\ell^2$ for all $s$. If $\dg(e,(z,t))\le r$, then for every $\eps>0$ there is a curve from $e$ to $(z,t)$ of length less than $r+\eps$. We apply these bounds with $\ell=r+\eps$ and let $\eps$ tend to zero.

(iii) By left invariance let $p=e$ and $q=(z,t)$, and put $r=\dg(e,q)\le1$. Since $r\le1$, we have $r\le r^{1/2}$. By (ii), the two coordinates of $z$ are at most $r\le r^{1/2}$ in absolute value, so $|z|^2\le(2r^{1/2})^2$ and $|z|\le2r^{1/2}$. Also $|t|\le r+r^2\le4r$, so $|t|^{1/2}\le2r^{1/2}$. By (i), $\dc(e,q)\le2r^{1/2}+4\cdot2r^{1/2}=10r^{1/2}$.

(iv) The curve $s\mapsto(sz,st)$ has velocity with components $(z,t)$, since $\omega(z,z)=0$. Hence $\dg(e,(x+iy,t))\le(x^2+y^2+t^2)^{1/2}\le|x|+|y|+|t|$. Let $p=(x+iy,t)$ and $q=(x'+iy',t')$. By left invariance,
\begin{equation}\label{coord}
\dg(p,q)\le|x'-x|+|y'-y|+\bigl|t'-t-\tfrac12(x(y'-y)-y(x'-x))\bigr| .
\end{equation}
Since $|x|,|y|\le M$, the right-hand side is at most $(3+M)|p-q|$.

(v) By (iii) and $\dg\le\dc$, the two metrics induce the same topology. By \eqref{coord}, points that are close to $p$ in $\R^3$ are close for $\dg$. Conversely, let $p=(x+iy,t)$, $q=(x'+iy',t')$ and $r=\dg(p,q)$. By (ii) applied to $p^{-1}q$, we have $|x'-x|,|y'-y|\le r$ and $|t'-t-\frac12(x(y'-y)-y(x'-x))|\le r+r^2$, so $|t'-t|\le r(1+r+|x|+|y|)$, and $q$ is close to $p$ in $\R^3$ if $r$ is small. Given a Cauchy sequence for $\dg$, the distances between its members are bounded, so the coordinates $x$ and $y$ are bounded, and by these estimates all three coordinates form Cauchy sequences. Hence the coordinates converge, and the sequence converges for $\dg$.
\end{proof}

We use the following standard fact. If $L>0$, $f\colon\Hei\to\Hei$ is differentiable and $\|Df_p v\|\le L\|v\|$ for all $p$ and $v$, then $f$ is $L$-Lipschitz for $\dg$. Indeed, \eqref{norm} gives
\[
|v|_\infty\le(1+|p|_\infty)\,\|v\|\qquad\text{and}\qquad\|v\|\le(3+|p|_\infty)\,|v|_\infty
\]
for tangent vectors $v$ at $p$, where $|\cdot|_\infty$ is the maximum norm in the coordinates $(x,y,t)$. Let $M\ge0$. On the ball $|p|_\infty\le M$ the continuous function $|f(p)|_\infty$ has a bound $B\ge0$, and so $|Df_pv|_\infty\le(1+B)L(3+M)|v|_\infty$. By the mean value inequality, $f$ is Lipschitz in coordinates on this ball. So $f$ maps an absolutely continuous curve from $p$ to $q$ to an absolutely continuous curve from $f(p)$ to $f(q)$. By the chain rule its length is at most $L$ times as large, and we take the infimum over all such curves.

\section{The conjugacy lemma}\label{sec:conj}

\begin{proposition}\label{conj}
Let $T\colon\Hei\to\Hei$ be a bijection, and let $m,\lambda,L>1$ and $K\ge0$ be constants such that, for all $p,q\in\Hei$,
\begin{enumerate}
\item $\dc(T(p),\delta_m(p))\le K$,
\item $\dg(T(p),T(q))\ge\lambda\,\dg(p,q)$, and
\item $\dg(T(p),T(q))\le L\,\dg(p,q)$.
\end{enumerate}
Put $\alpha=\log m/\log L$. Then there is a homeomorphism $h\colon\Hei\to\Hei$ with $h\circ T=\delta_m\circ h$, with $\dc(h(p),p)\le K/(m-1)$ for all $p$, and with
\begin{equation}\label{holder}
\dc(h(p),h(q))\le m\Bigl(10+\frac{2K}{m-1}\Bigr)\dg(p,q)^{\alpha}\qquad\text{whenever }\dg(p,q)\le1.
\end{equation}
\end{proposition}

\begin{proof}
Write $\delta=\delta_m$. Both $T$ and $T^{-1}$ are continuous, by (iii) and (ii). By the fact at the end of Section~\ref{sec:metrics}, $\delta$ and $\delta^{-1}$ are Lipschitz for $\dg$ with constants $m^2$ and $m^{-1}$.

\emph{The map $h$.} Let $h_n=\delta^{-n}\circ T^n$. Since $\delta^{-n-1}$ multiplies $\dc$ by $m^{-n-1}$, (i) gives
\[
\dc(h_{n+1}(p),h_n(p))=m^{-n-1}\,\dc\bigl(T(T^np),\delta(T^np)\bigr)\le Km^{-n-1}.
\]
Since $\dg\le\dc$, the points $h_n(p)$ form a Cauchy sequence for $\dg$. Since $\dg$ is complete, they converge to a point $h(p)$. Upper bounds for $\dc$ pass to limits for $\dg$: if $\dc(x,y_k)\le b$ for all large $k$ and $\dg(y_k,y)\to0$, then $\dc(x,y)\le b+10\,\dg(y_k,y)^{1/2}$ for all large $k$ by Lemma~\ref{metrics}(iii), so $\dc(x,y)\le b$. By induction on $j$ and the triangle inequality, the bounds above give
\[
\dc(h_n(p),h_{n+j}(p))\le\frac{K}{m-1}\,m^{-n}(1-m^{-j})\le\frac{K}{m-1}\,m^{-n}
\]
for all $n,j\ge0$. Letting $j$ tend to infinity, we get
\begin{equation}\label{approx}
\dc(h_n(p),h(p))\le\frac{K}{m-1}\,m^{-n}
\end{equation}
for all $n\ge0$. Hence $h_n$ converges to $h$ uniformly for $\dg$, and $h$ is continuous. For $n=0$, \eqref{approx} is $\dc(h(p),p)\le K/(m-1)$. Letting $n$ tend to infinity in $h_n\circ T=\delta\circ h_{n+1}$, we get $h\circ T=\delta\circ h$.

\emph{The inverse.} Let $k_n=T^{-n}\circ\delta^n$. By (ii), $T^{-1}$ is $\lambda^{-1}$-Lipschitz for $\dg$. Let $q=\delta^n(p)$ and $r=T^{-1}(\delta(q))$. Since $\delta(q)=T(r)$, (i) gives
\[
\dg(k_{n+1}(p),k_n(p))\le\lambda^{-n}\,\dg(r,q)\le\lambda^{-n}\,\dc(r,q)=\lambda^{-n}m^{-1}\,\dc(\delta(r),T(r))\le\frac Km\lambda^{-n}.
\]
Since $\dg$ is complete, the points $k_n(p)$ converge for $\dg$ to a point $k(p)$, and $\dg(k_n(p),k(p))\le\frac Km\,\lambda^{-n}/(1-\lambda^{-1})$. This bound does not depend on $p$, so the convergence is uniform, and $k$ is continuous.

We have $h\circ k=\id$. Indeed, let $q=\delta^n(p)$ and $y=k_n(p)=T^{-n}(q)$. Then $\delta^n(h(y))=h(T^n(y))=h(q)$, so
\[
\dc(h(k_n(p)),p)=m^{-n}\,\dc(h(q),q)\le\frac{Km^{-n}}{m-1},
\]
and we let $n$ tend to infinity, using $\dg\le\dc$ and the continuity of $h$. Moreover $h$ is injective. If $h(p)=h(q)$, then $\dc(h_n(p),h_n(q))\le\frac{2K}{m-1}m^{-n}$ by \eqref{approx}. Since $\dc(h_n(p),h_n(q))=m^{-n}\,\dc(T^np,T^nq)$, we get by (ii)
\[
\lambda^n\,\dg(p,q)\le\dg(T^np,T^nq)\le\dc(T^np,T^nq)\le\frac{2K}{m-1}
\]
for every $n$, and $p=q$. Hence $h$ is a bijection with inverse $k$, and both are continuous.

\emph{The H\"older bound.} If $\dg(p,q)=0$, then $p=q$ and there is nothing to prove. Let $0<\dg(p,q)\le1$, and let $n\ge0$ be an integer with $L^n\le1/\dg(p,q)<L^{n+1}$. By (iii), $\dg(T^np,T^nq)\le1$, so $\dc(T^np,T^nq)\le10$ by Lemma~\ref{metrics}(iii). Hence $\dc(h_n(p),h_n(q))=m^{-n}\,\dc(T^np,T^nq)\le10\,m^{-n}$. By the triangle inequality and \eqref{approx},
\[
\dc(h(p),h(q))\le\dc(h(p),h_n(p))+\dc(h_n(p),h_n(q))+\dc(h_n(q),h(q))\le m^{-n}\Bigl(10+\frac{2K}{m-1}\Bigr).
\]
Finally $L^\alpha=m$ and $\alpha>0$, so $\dg(p,q)^{-\alpha}\le(L^{n+1})^\alpha=m^{n+1}$. Hence $m^{-n}\le m\,\dg(p,q)^{\alpha}$.
\end{proof}

\section{Reduction to a map at a fixed scale}\label{sec:reduction}

\subsection{From tangent vectors to the theorem}
We write $\|v\|$ for the norm of a tangent vector $v$ of $\Hei$ defined in Section~\ref{sec:metrics}.

\begin{proposition}\label{expander}
Let $T\colon\Hei\to\Hei$ be a differentiable bijection with continuous inverse, and let $m,\lambda,L>1$ and $K\ge0$ be constants such that
\[
\lambda\|v\|\le\|DT_p(v)\|\le L\|v\|\qquad\text{and}\qquad\dc(T(p),\delta_m(p))\le K
\]
for all $p\in\Hei$ and all tangent vectors $v$ at $p$. Let $0\le\alpha\le\log m/\log L$, where we read $0^0=1$ if $\alpha=0$. Then there is a homeomorphism $F\colon\R^3\to(\Hei,\dc)$ that is $\alpha$-H\"older on every bounded set.
\end{proposition}

\begin{proof}
By the fact at the end of Section~\ref{sec:metrics}, $T$ is $L$-Lipschitz for $\dg$. Since $\lambda>0$, the derivative $DT_p$ is injective, hence invertible. Since $T^{-1}$ is also continuous, it is differentiable, and its derivative at $T(p)$ is $(DT_p)^{-1}$. This inverse multiplies norms by at most $\lambda^{-1}$. So $T^{-1}$ is $\lambda^{-1}$-Lipschitz for $\dg$, and $\dg(T(p),T(q))\ge\lambda\,\dg(p,q)$. Hence Proposition~\ref{conj} applies. Let $h$ be the homeomorphism that it gives, let $\beta=\log m/\log L$ and $c=K/(m-1)$, and let $F$ be $h$, regarded as a map from $\R^3$ with its usual topology to $(\Hei,\dc)$. It is a homeomorphism by Lemma~\ref{metrics}(v).

Let $B\subset\R^3$ be bounded, let $M\ge0$ be a bound for the norms of its points, and let $p,q\in B$. Put $\rho=\dg(p,q)$. By Lemma~\ref{metrics}(iv), $\rho\le(3+M)|p-q|$. Put
\[
C_1=m(10+2c),\qquad D=2c+2(2M+4\sqrt M),\qquad C_*=\max(C_1,D).
\]
If $\rho\le1$, then $\rho^\beta\le\rho^\alpha\le\bigl((3+M)|p-q|\bigr)^\alpha$ since $\alpha\le\beta$, and \eqref{holder} gives
\[
\dc(F(p),F(q))\le C_1\rho^\beta\le C_*\bigl((3+M)|p-q|\bigr)^\alpha.
\]
If $\rho>1$, we use that $\dc(h(p),p)\le c$ and $\dc(h(q),q)\le c$, and that $\dc(e,p)$ and $\dc(e,q)$ are at most $2M+4\sqrt M$ by Lemma~\ref{metrics}(i). By the triangle inequality,
\[
\dc(F(p),F(q))\le D\le C_*\le C_*\bigl((3+M)|p-q|\bigr)^\alpha,
\]
because $(3+M)|p-q|\ge\rho>1$. So $F$ is $\alpha$-H\"older on $B$ with constant $C_*(3+M)^\alpha$.
\end{proof}

\subsection{Polarised coordinates and the lattice}
From now on we also use the coordinates
\[
(c,y,s)=\varphi(x+iy,t)=\bigl(x,\,y,\,t+\tfrac12xy\bigr)
\]
on $\Hei$. In these coordinates the product is $(c,y,s)(c',y',s')=(c+c',\,y+y',\,s+s'+cy')$. For $\gamma=(\gamma_1,\gamma_2,\gamma_3)$ and $p=(c,y,s)$ in $\R^3$ we write
\[
\gamma p=(\gamma_1+c,\ \gamma_2+y,\ \gamma_3+s+\gamma_1y),\qquad A_\gamma(v_1,v_2,v_3)=(v_1,\,v_2,\,v_3+\gamma_1v_2).
\]
The linear map $A_\gamma$ is the derivative of $p\mapsto\gamma p$ at every point, and its determinant is $1$. Let
\[
\Gamma=\Z\times2\pi\Z\times2\pi\Z,\qquad Q=[0,1]\times[0,2\pi]\times[0,2\pi].
\]
A map $g\colon\R^3\to\R^3$ is \emph{equivariant} if $g(\gamma p)=\gamma g(p)$ for all $\gamma\in\Gamma$ and $p\in\R^3$. A function $f$ on $\R^3$ is \emph{invariant} if $f(\gamma p)=f(p)$ for all such $\gamma$ and $p$.

\begin{lemma}\label{lattice}
For every $p\in\R^3$ there are $\gamma\in\Gamma$ with $\gamma p\in Q$, and $\gamma'\in\Gamma$ and $q\in Q$ with $\gamma'q=p$. Hence every continuous invariant function with values in a normed space is bounded, and every continuous invariant real-valued function attains its minimum.
\end{lemma}

\begin{proof}
Let $p=(c,y,s)$. For the first statement, let $\gamma_1=-\lfloor c\rfloor$, and choose $\gamma_2$ and $\gamma_3$ in $2\pi\Z$ such that $\gamma_2+y$ and $\gamma_3+s+\gamma_1y$ are in $[0,2\pi]$. For the second, let $k=\lfloor c\rfloor$, choose $l\in\Z$ such that $y_0=y-2\pi l$ is in $[0,2\pi]$, and choose $n\in\Z$ such that $s_0=s-ky_0-2\pi n$ is in $[0,2\pi]$. Then $p=\gamma'q$ with $\gamma'=(k,2\pi l,2\pi n)$ and $q=(c-k,y_0,s_0)$. So an invariant function takes all its values on the compact set $Q$.
\end{proof}

\subsection{Maps at a fixed scale}
A \emph{fixed-scale pair} consists of smooth maps $g,V\colon\R^3\to\R^3$ for which there are constants $\kappa>0$ and $0<\tau_0\le1$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g$ is equivariant,
\item $V(\gamma p)=A_\gamma V(p)$ for all $\gamma\in\Gamma$ and $p\in\R^3$,
\item at every point, the third component of $\partial_sg$ is the product of the first component of $g$ and the second component of $\partial_sg$, and
\item $\det D(g+aV)\ge\kappa a$ at every point for all $0<a\le\tau_0$.
\end{enumerate}
Condition (c) says that at every point $g(p)$ the vertical component of $\partial_sg(p)$ is zero, that is, $g$ maps the lines in direction $s$ to horizontal curves. We write $g_a=g+aV$.

We need a criterion for homeomorphisms.

\begin{lemma}\label{covering}
Let $E$ be a finite-dimensional real normed space, and let $G\colon E\to E$ be a $C^1$ map with invertible derivatives such that for every $R$ there is an $R'$ with $|x|\le R'$ whenever $|G(x)|\le R$. Then $G$ is a homeomorphism.
\end{lemma}

\begin{proof}
By the inverse function theorem, $G$ is a local homeomorphism. Preimages of compact sets are closed and bounded, hence compact, so $G$ is proper. A proper local homeomorphism is a covering map, and a covering map from a path-connected space to a simply connected space is a homeomorphism.
\end{proof}

For $w,u\in\R^3$ let $\fr_w(u)=(u_1,u_2,u_3-w_1u_2)$. These are the components of the tangent vector $u$ at the point $w$ in the frame
\[
X_1=\partial_c,\qquad X_2=\partial_y+c\,\partial_s,\qquad X_3=\partial_s.
\]
Let $|\cdot|_\infty$ be the maximum norm on $\R^3$.

\begin{lemma}\label{scale}
Let $(g,V)$ be a fixed-scale pair with constants $\kappa$ and $\tau_0$. For $0\le a\le1$ and $p\in\R^3$, let $C_a(p)$ be the matrix with columns
\[
\fr_{g_a(p)}\bigl(Dg_a(p)X_i(p)\bigr),\qquad i=1,2,3 .
\]
\begin{enumerate}
\item There is $M\ge1$ such that, for all $0\le a\le1$ and $p\in\R^3$, the entries of $C_a(p)$ are at most $M$ in absolute value, and the entry in the last row and last column is at most $Ma$ in absolute value.
\item If $0<a\le\tau_0$, then $\det C_a(p)=\det Dg_a(p)\ge\kappa a$ for all $p$.
\item For every $a\in\R$ there is $B\ge0$ such that $|p^{-1}g_a(p)|_\infty\le B$ for all $p$, where the product is taken in the coordinates $(c,y,s)$.
\item If $0<a\le\tau_0$, then $g_a$ is a homeomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $\fr_{\gamma w}(A_\gamma u)=\fr_w(u)$ and $A_\gamma X_i(p)=X_i(\gamma p)$. Differentiating (a) and (b), we get $Dg(\gamma p)A_\gamma=A_\gamma Dg(p)$ and $DV(\gamma p)A_\gamma=A_\gamma DV(p)$. Hence the functions
\[
u_i(p)=\fr_{g(p)}\bigl(Dg(p)X_i(p)\bigr),\qquad x_i(p)=\fr_{g(p)}\bigl(DV(p)X_i(p)\bigr)
\]
are invariant. The first component $V_1$ of $V$ is invariant by (b). These functions are continuous, so by Lemma~\ref{lattice} there is $M_0\ge0$ that bounds $|u_i|_\infty$, $|x_i|_\infty$ and $|V_1|$. By the definition of $\fr$, the first two entries of the $i$th column of $C_a(p)$ are those of $u_i+ax_i$, and the third one is
\[
u_{i,3}+a\,x_{i,3}-a\,V_1\,(u_{i,2}+a\,x_{i,2}).
\]
So all entries are at most $M=2M_0+2M_0^2+1$ in absolute value. By (c), $u_{3,3}=0$, so the last entry of the last column is $a\bigl(x_{3,3}-V_1(u_{3,2}+a\,x_{3,2})\bigr)$, which is at most $Ma$ in absolute value.

(ii) Let $e_1,e_2,e_3$ be the standard basis, so that $X_1=e_1$, $X_2(p)=e_2+p_1e_3$ and $X_3=e_3$. We insert this and the formula for $\fr$ into the determinant of $C_a(p)$ and expand it. The terms with $p_1$ and with the first coordinate of $g_a(p)$ cancel, and we get $\det Dg_a(p)$. The inequality is (d).

(iii) By (a) and (b), $g_a$ is equivariant. The product $p^{-1}q$ has coordinates $(q_1-p_1,\,q_2-p_2,\,q_3-p_3-p_1(q_2-p_2))$, and $(\gamma p)^{-1}(\gamma q)=p^{-1}q$. So $p\mapsto p^{-1}g_a(p)$ is continuous and invariant, and it is bounded by Lemma~\ref{lattice}.

(iv) Let $B$ be as in (iii) and suppose that $|g_a(p)|_\infty\le R$. Then the first two coordinates of $p$ are at most $R+B$ in absolute value, and the third one is at most $R+B+(R+B)B$ by the formula for $p^{-1}q$. By (d), $\det Dg_a\ge\kappa a>0$ everywhere, so the derivatives of $g_a$ are invertible. So $g_a$ is a homeomorphism by Lemma~\ref{covering}.
\end{proof}

Now we rescale. For $r>0$ put $D_r=\diag(r,r,r^2)$.

\begin{lemma}\label{matrix}
Let $r\ge1$ and $a=1/r$, and let $C$ be a real $3\times3$ matrix whose entries are at most $M$ in absolute value. Let $|\cdot|$ be the Euclidean norm on $\R^3$.
\begin{enumerate}
\item If $|C_{33}|\le Ma$, then $|D_rCD_r\,\xi|\le9Mr^3\,|\xi|$ for all $\xi\in\R^3$.
\item If $M>0$, $\kappa>0$ and $\det C\ge\kappa a$, then $|D_rCD_r\,\xi|\ge\dfrac{\kappa r}{18M^2}\,|\xi|$ for all $\xi\in\R^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The entries of $D_rCD_r$ are $r^2C_{ij}$ for $i,j\le2$, then $r^3C_{i3}$ and $r^3C_{3j}$ for $i,j\le2$, and $r^4C_{33}$. All of them are at most $Mr^3$ in absolute value. So each component of $D_rCD_r\,\xi$ is at most $3Mr^3|\xi|$ in absolute value, and the norm is at most the sum of the three.

(ii) Let $o=D_rCD_r\,\xi$, and let $d_1=d_2=1$ and $d_3=2$. By Cramer's rule and $ar=1$, we have $\det(C)\,\xi_i=\sum_jc_{ij}o_j$, where $c_{ij}$ is $a^{d_i+d_j}$ times the cofactor of $C$ in row $j$ and column $i$. The cofactors are at most $2M^2$ in absolute value and $a\le1$, so $|c_{ij}|\le2M^2a^2$. Hence $\kappa a|\xi_i|\le6M^2a^2|o|$ for each $i$. Dividing by $a$ and summing over $i$, we get $\kappa|\xi|\le18M^2a\,|o|$, and the claim follows since $ar=1$.
\end{proof}

\begin{proposition}\label{rescale}
Let $(g,V)$ be a fixed-scale pair with constants $\kappa$ and $\tau_0$. Then there is $M\ge1$ such that for every $r>1$ with $1/r\le\tau_0$ and $\kappa r>18M^2$ there is a map $T$ that satisfies the hypotheses of Proposition~\ref{expander} with
\[
m=r^2,\qquad L=9Mr^3
\]
and some $\lambda>1$ and $K\ge0$.
\end{proposition}

\begin{proof}
Let $M$ be as in Lemma~\ref{scale}(i), and let $a=1/r$ and $\lambda=\kappa r/(18M^2)$. Let $G=\varphi^{-1}\circ g_a\circ\varphi$ and $T=\delta_r\circ G\circ\delta_r$. In the coordinates $(c,y,s)$ the dilation $\delta_r$ is the linear map $D_r$, so $T=\varphi^{-1}\circ D_r\circ g_a\circ D_r\circ\varphi$. By Lemma~\ref{scale}(iv), $T$ is a homeomorphism, and it is differentiable. Moreover $m,L>1$ since $r>1$ and $M\ge1$, and $\lambda>1$ by assumption.

\emph{Tangent vectors.} Let $v=(v_1,v_2,v_3)$ be a tangent vector at $p=(x+iy,t)$ in the coordinates $(x,y,t)$. Differentiating $\varphi$, we get
\[
\fr_{\varphi(p)}\bigl(D\varphi_p(v)\bigr)=\bigl(v_1,\ v_2,\ v_3-\tfrac12(xv_2-yv_1)\bigr).
\]
By \eqref{norm}, the Euclidean norm of this vector is $\|v\|$. So the norm of a tangent vector of $\Hei$ is the Euclidean norm of its components in the frame $X_1,X_2,X_3$. Since $\fr_{D_rw}(D_ru)=D_r\fr_w(u)$, if $v$ has components $\xi$, then $DT_p(v)$ has the components $D_rC_a(D_r\varphi(p))D_r\,\xi$. By Lemma~\ref{scale}(i) and~(ii), Lemma~\ref{matrix} applies to the matrix $C_a(D_r\varphi(p))$, and it gives $\lambda\|v\|\le\|DT_p(v)\|\le L\|v\|$.

\emph{Displacement.} Let $B$ be as in Lemma~\ref{scale}(iii), let $q=\delta_r(p)$ and let $(k_1,k_2,k_3)$ be the coordinates $(c,y,s)$ of $q^{-1}G(q)$. Then $|k_i|\le B$, and $q^{-1}G(q)=(k_1+ik_2,\,k_3-\frac12k_1k_2)$ in the coordinates $(z,t)$. By symmetry, left invariance and Lemma~\ref{metrics}(i),
\[
\dc(G(q),q)\le(k_1^2+k_2^2)^{1/2}+4\bigl|k_3-\tfrac12k_1k_2\bigr|^{1/2}\le2B+4(B+B^2)^{1/2}.
\]
Since $T(p)=\delta_r(G(q))$ and $\delta_{r^2}(p)=\delta_r(q)$, we get $\dc(T(p),\delta_m(p))\le K$ with $K=r\bigl(2B+4(B+B^2)^{1/2}\bigr)$.
\end{proof}

\begin{proposition}\label{reduction}
If there is a fixed-scale pair, then Theorem~\ref{existence} holds.
\end{proposition}

\begin{proof}
Let $0<\alpha<\frac23$, and let $\kappa$, $\tau_0$ and $M$ be as in Proposition~\ref{rescale}. Put
\[
r=\max\Bigl(\frac1{\tau_0},\ \frac{18M^2}\kappa,\ \exp\Bigl(\frac{\alpha\log(9M)}{2-3\alpha}\Bigr)\Bigr)+1 .
\]
Then $r>1$, $1/r\le\tau_0$ and $\kappa r>18M^2$. Since $(2-3\alpha)\log r\ge\alpha\log(9M)$, we have $2\log r\ge\alpha\,(\log(9M)+3\log r)$, and since $\log(9Mr^3)>0$,
\[
\alpha\le\frac{\log(r^2)}{\log(9Mr^3)}=\frac{\log m}{\log L}
\]
for the constants in Proposition~\ref{rescale}. Now Proposition~\ref{expander} applies to the map $T$ of Proposition~\ref{rescale}.
\end{proof}

Sections~\ref{sec:densities} to~\ref{sec:proof} construct a fixed-scale pair.

\section{One-forms on \texorpdfstring{$\R^3$}{R3}}\label{sec:densities}

We use the coordinates $(c,y,s)$ on $\R^3$. The formulas in this section hold for any other names of the three coordinates, and we use them for other coordinates in Section~\ref{sec:disc}. For a one-form $\beta=P\,dc+Q\,dy+R\,ds$ we put, at every point where $P$, $Q$ and $R$ are differentiable,
\begin{equation}\label{curl}
\curl\beta=\bigl(R_y-Q_s,\ P_s-R_c,\ Q_c-P_y\bigr),
\end{equation}
where subscripts denote partial derivatives. For one-forms $\beta$ and $\beta'$ we write $\beta\cdot\curl\beta'$ for the function $\beta(\curl\beta')$. Then $\beta\wedge d\beta=(\beta\cdot\curl\beta)\,dc\wedge dy\wedge ds$. The \emph{density} of $\beta$ and the \emph{mixed density} of $\beta$ and $\beta'$ are
\[
\J(\beta)=-\beta\cdot\curl\beta,\qquad\M(\beta,\beta')=-(\beta\cdot\curl\beta'+\beta'\cdot\curl\beta).
\]
Identities between these functions are meant at the points where the forms whose curls occur in them are differentiable. Expanding, we get for three one-forms and real numbers $u_1,u_2,u_3$
\begin{equation}\label{quad}
\J\Bigl(\sum_{i=1}^3u_i\beta_i\Bigr)=\sum_{i=1}^3u_i^2\J(\beta_i)+\sum_{1\le i<j\le3}u_iu_j\M(\beta_i,\beta_j).
\end{equation}
In particular, $\M(\beta,\beta')=\J(\beta+\beta')-\J(\beta)-\J(\beta')$. Let
\[
\theta=ds-c\,dy.
\]
Condition (c) in the definition of a fixed-scale pair says that $\theta_{g(p)}(\partial_sg(p))=0$ for all $p$. A one-form $\beta$ on $\R^3$ is \emph{invariant} if its pullback under $p\mapsto\gamma p$ is $\beta$ for every $\gamma\in\Gamma$, that is, if $\beta_{\gamma p}(A_\gamma v)=\beta_p(v)$.

\begin{lemma}\label{forms}
Let $\beta$ be a one-form on $\R^3$. In \textup{(iii)} and in the second statement of \textup{(vi)} let $\beta$ be $C^1$.
\begin{enumerate}
\item If $f$ is a $C^2$ function, then $\beta\cdot\curl df=0$ and $\J(\beta+df)=\J(\beta)-df\cdot\curl\beta$.
\item If $\mu$ is a function, then $\J(\mu\beta)=\mu^2\J(\beta)$ at every point where $\mu$ and $\beta$ are differentiable.
\item If $G\colon\R^3\to\R^3$ is a $C^2$ map, then $\J(G^*\beta)=\det(DG)\cdot\J(\beta)\circ G$.
\item If $\beta$ is smooth and $\J(\beta)$ has no zero, then $\beta$ is a contact form.
\item We have $\J(\theta)=1$. Let $\omega=P\,dc+Q\,dy+ds$, where $P$ and $Q$ are differentiable at a point. If $P_s=0$ there, then $\M(\omega,\theta)=1+P_y-Q_c$. If $P_s=Q_s=0$ there, then $\J(\omega)=P_y-Q_c$, so that $\M(\omega,\theta)=1+\J(\omega)$.
\item The form $\theta$ is invariant. If $\beta$ is invariant, then $\J(\beta)$ is invariant. If $f$ is an invariant $C^1$ function, then $df$ is invariant. If $\beta$ is invariant and $G$ is equivariant and $C^1$, then $G^*\beta$ is invariant.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Second derivatives are symmetric, so $\curl df=0$. Now expand $\J(\beta+df)$.

(ii) We have $d(\mu\beta)=\mu\,d\beta+d\mu\wedge\beta$. If we expand $\J(\mu\beta)$ in coordinates, the terms from $d\mu\wedge\beta$ cancel.

(iii) Second derivatives of $G$ are symmetric, so $d(G^*\beta)=G^*d\beta$. Let $e_1,e_2,e_3$ be the standard basis of $\R^3$. For a $C^1$ one-form $\beta$ we have
\[
-\J(\beta)=\beta(e_1)\,d\beta(e_2,e_3)-\beta(e_2)\,d\beta(e_1,e_3)+\beta(e_3)\,d\beta(e_1,e_2).
\]
So with $A=DG_p$ and with $b$ and $\Omega$ for the values of $\beta$ and $d\beta$ at $G(p)$,
\[
-\J(G^*\beta)(p)=b(Ae_1)\,\Omega(Ae_2,Ae_3)-b(Ae_2)\,\Omega(Ae_1,Ae_3)+b(Ae_3)\,\Omega(Ae_1,Ae_2).
\]
We expand the vectors $Ae_i$ in the standard basis and collect terms. The result is $-\det(A)$ times the value of $\J(\beta)$ at $G(p)$.

(iv) The form $\beta$ has no zero. Suppose that $\beta(v)=0$ at a point and that $d\beta(v,u)=0$ for all $u$ with $\beta(u)=0$. We regard $\beta$ as a vector $b$ and take $u=b\times v$, which satisfies $\beta(u)=0$. Since $\beta(v)=0$, expanding $d\beta(v,u)$ gives $(v_1^2+v_2^2+v_3^2)\,(\beta\cdot\curl\beta)=0$ in coordinates. Hence $v=0$, so $d\beta$ is nondegenerate on the kernel of $\beta$.

(v) We have $\curl\theta=(0,0,-1)$ and $\curl\omega=(-Q_s,P_s,Q_c-P_y)$. Hence $\theta\cdot\curl\theta=\omega\cdot\curl\theta=-1$. If $P_s=0$, then $\theta\cdot\curl\omega=Q_c-P_y$, since the first coefficient of $\theta$ is $0$. If also $Q_s=0$, then $\omega\cdot\curl\omega=Q_c-P_y$.

(vi) At $\gamma p$ the form $\theta$ takes $A_\gamma v$ to $v_3+\gamma_1v_2-(\gamma_1+c)v_2=v_3-cv_2$. The statement on $\J(\beta)$ is (iii) for $p\mapsto\gamma p$, whose derivative has determinant $1$. The other two statements follow from the chain rule.
\end{proof}

\section{From one-forms to a fixed-scale pair}\label{sec:forms}

In this section we prove the following theorem.

\begin{theorem}\label{construction}
Let $\eta$ and $\theta_0$ be smooth invariant one-forms and let $f$ be a smooth invariant function on $\R^3$ such that
\begin{enumerate}
\item $\eta(\partial_s)=0$,
\item at every point, $\J(\eta)>0$ or $\eta=0$,
\item $\J(\eta+df+\lambda\theta_0)>0$ for all $\lambda\ge0$, and
\item $\M(\theta_0,\theta)>0$.
\end{enumerate}
Then there is a fixed-scale pair.
\end{theorem}

\subsection{A path of contact forms}

\begin{lemma}\label{path}
Let $\beta$ and $\theta_0$ be invariant $C^1$ one-forms with $\J(\beta+\lambda\theta_0)>0$ for all $\lambda\ge0$ and $\M(\theta_0,\theta)>0$. Then there is $N>0$ such that
\[
\J\bigl((1-u)^2\beta+Nu(1-u)\,\theta_0+u^2\theta\bigr)>0\qquad\text{for all }0\le u\le1.
\]
\end{lemma}

\begin{proof}
The functions $\M(\beta,\theta)$ and $\M(\theta_0,\theta)$ are invariant by \eqref{quad} and Lemma~\ref{forms}(vi). By Lemma~\ref{lattice} there is $H\ge0$ with $|\M(\beta,\theta)|\le H$, and $\M(\theta_0,\theta)$ has a minimum $m_0>0$. Put $b=(H+1)/m_0$. The function $\J(\beta+\lambda\theta_0)(p)$ is continuous in $(\lambda,p)$ and positive on the compact set $[0,b]\times Q$. Let $m_1>0$ be its minimum there. Since $\J(\beta+\lambda\theta_0)$ is invariant, it is at least $m_1$ at every point for $0\le\lambda\le b$. Let
\[
N=1+\frac{b^2H}{m_1}.
\]
For $u=1$ the form is $\theta$, and $\J(\theta)=1$. Let $0\le u<1$, and put $\lambda=Nu/(1-u)$ and $\eps=N^{-2}$. Then the form in the lemma is $(1-u)^2(\beta+\lambda\theta_0+\eps\lambda^2\theta)$. By \eqref{quad} its density is $(1-u)^4$ times
\[
\J(\beta+\lambda\theta_0)+\eps\lambda^2\bigl(\M(\beta,\theta)+\lambda\M(\theta_0,\theta)\bigr)+\eps^2\lambda^4 .
\]
If $\lambda\le b$, then the first term is at least $m_1$, and the second one is at least $-\eps b^2H$. Since $b^2H/m_1<N\le N^2$, we have $\eps b^2H<m_1$, so the sum is positive. If $\lambda\ge b$, then the first term is positive, and $\M(\beta,\theta)+\lambda\M(\theta_0,\theta)\ge-H+bm_0=1$, so the sum is positive.
\end{proof}

\subsection{Vector fields of linear growth}

\begin{lemma}\label{complete}
Let $E$ be a finite-dimensional real normed space.
\begin{enumerate}
\item Let $X_t$, $t\in\R$, be a time-dependent vector field on $E$ that is $C^1$ in $(t,x)$. If there is a constant $C$ with $|X_t(x)|\le C(1+|x|)$ for all $t$ and $x$, then the vector field $(1,X_t(x))$ on $\R\times E$ is complete.
\item Let $X$ be a $C^1$ vector field on $E$. If there is a constant $C$ with $|X(x)|\le C(1+|x|)$ for all $x$, then $X$ is complete.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $e$ be a linear isomorphism from $E$ to a Euclidean space, let $k_1$ and $k_2$ be the operator norms of $e$ and $e^{-1}$, and let
\[
\ell(t,x)=\log(1+t^2+|e(x)|^2).
\]
This function is proper, since $1+t^2+|e(x)|^2$ is at least $(1+k_2)^{-2}(1+|(t,x)|^2)$ for the maximum norm on $\R\times E$. Since $|x|\le k_2|e(x)|$, we have $|e(X_t(x))|\le C'(1+|e(x)|)$ with $C'=k_1C(1+k_2)$. Hence the derivative of $\ell$ along $(1,X_t)$ satisfies
\[
\frac{|2t+2\langle e(x),e(X_t(x))\rangle|}{1+t^2+|e(x)|^2}\le1+3C',
\]
because $2|t|\le1+t^2$ and $2v(1+v)\le3(1+v^2)$ for $v=|e(x)|$. A $C^1$ vector field is complete if the derivative along it of some differentiable proper function is bounded. This proves (i). For (ii) we use the function $x\mapsto\ell(0,x)$. It is proper, since $x\mapsto(0,x)$ is a closed embedding, and by the same computation its derivative along $X$ is at most $1+3C'$ in absolute value.
\end{proof}

\subsection{Gray's theorem}
For the next two lemmas we need a bound for the derivatives of the maps $q\mapsto\gamma q$. We use the maximum norm on $\R^3$. If $\gamma\in\Gamma$ and $q\in Q$, then $|q|_\infty\le7$, and the operator norm of $A_\gamma$ is at most
\begin{equation}\label{growth}
1+|\gamma_1|\le1+|\gamma_1+q_1|+7\le8(1+|\gamma q|_\infty).
\end{equation}

The Reeb field of a contact form $\beta$ is the vector field $R$ with $\beta(R)=1$ and $d\beta(R,\cdot)=0$.

\begin{lemma}\label{gray}
Let $\beta_t$, $t\in\R$, be a family of invariant one-forms that is smooth in $t$ and the point, such that $\beta_t=\beta_0$ for $t\le0$, $\beta_t=\beta_1$ for $t\ge1$, and $\J(\beta_t)$ has no zero for any $t$. Then there is a smooth equivariant map $\Psi\colon\R^3\to\R^3$ such that at every point $\Psi^*\beta_1$ is a positive multiple of $\beta_0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{forms}(iv), all $\beta_t$ are contact forms. Let $Y_t$ be the vector field in the kernel of $\beta_t$ with
\[
d\beta_t(Y_t,v)+(\partial_t\beta_t)(v)=0\qquad\text{for all }v\text{ in the kernel of }\beta_t,
\]
and let $R_t$ be the Reeb field of $\beta_t$. The field $Y_t$ is the vector field of Gray's theorem \cite{Gray}. It is smooth in $t$ and the point, and it satisfies Gray's equation
\begin{equation}\label{grayeq}
\mathcal L_{Y_t}\beta_t+\partial_t\beta_t=\nu_t\beta_t,\qquad\nu_t=(\partial_t\beta_t)(R_t).
\end{equation}
The pullback under $p\mapsto\gamma p$ preserves $\beta_t$, $d\beta_t$ and $\partial_t\beta_t$, and the derivative $A_\gamma$ of this map is invertible. So $A_\gamma Y_t(p)$ satisfies the equations that determine $Y_t(\gamma p)$, and $Y_t(\gamma p)=A_\gamma Y_t(p)$. For $t<0$ and $t>1$ the kernel of $\beta_t$ does not change near $t$, so $Y_t=0$. Let $M\ge0$ be a bound for $|Y_t|_\infty$ on the compact set $[0,1]\times Q$. By Lemma~\ref{lattice} and \eqref{growth}, $|Y_t(p)|_\infty\le8M(1+|p|_\infty)$ for all $t$ and $p$. By Lemma~\ref{complete}(i), the flow of $Y_t$ is defined for all times. Let $\Psi_{t}$ be its map from time $0$ to time $t$, and let $\Psi=\Psi_1$. The flow commutes with the maps $p\mapsto\gamma p$, since these preserve $Y_t$, so $\Psi$ is equivariant. By \eqref{grayeq},
\[
\Psi^*\beta_1=\exp\Bigl(\int_0^1\nu_t\circ\Psi_t\,dt\Bigr)\beta_0 .\qedhere
\]
\end{proof}

\subsection{The Reeb flow}

\begin{lemma}\label{reeb}
Let $\beta$ be a smooth invariant one-form such that $\J(\beta)$ has no zero, and let $f_1$ be a smooth invariant function. Then there is a smooth equivariant map $\Phi\colon\R^3\to\R^3$ with $\Phi^*\beta=\beta+df_1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{forms}(iv), $\beta$ is a contact form. Let $R$ be its Reeb field, which is smooth. Since $\beta$ is invariant, $R(\gamma p)=A_\gamma R(p)$. Let $M\ge0$ be a bound for $|R|_\infty$ on $Q$. As above, $|R(p)|_\infty\le8M(1+|p|_\infty)$, and $R$ is complete by Lemma~\ref{complete}(ii). Let $\Phi_t$ be the flow of $R$. It is smooth in $t$ and the point, and it satisfies $\Phi_t^*\beta=\beta$. Put
\[
\Phi(p)=\Phi_{f_1(p)}(p).
\]
For $\gamma\in\Gamma$ the curve $t\mapsto\gamma\,\Phi_t(p)$ is an integral curve of $R$ that starts at $\gamma p$, so it is $t\mapsto\Phi_t(\gamma p)$. Since $f_1$ is invariant, $\Phi$ is equivariant. With $\tau=f_1(p)$, the derivative of $\Phi$ at $p$ takes $v$ to $df_1(v)\,R(\Phi(p))+D(\Phi_\tau)_p(v)$. Since $\beta(R)=1$ and $\Phi_t^*\beta=\beta$, we get $\Phi^*\beta=\beta+df_1$.
\end{proof}

\subsection{Proof of Theorem~\ref{construction}}
Let $\chi\colon\R\to[0,1]$ be the smooth nondecreasing function
\begin{equation}\label{chi}
\chi(u)=\frac{e(u)}{e(u)+e(1-u)},\qquad e(u)=\begin{cases}\exp(-1/u)&\text{if }u>0,\\0&\text{if }u\le0.\end{cases}
\end{equation}
It is $0$ for $u\le0$, positive for $u>0$ and $1$ for $u\ge1$.

\begin{proof}[Proof of Theorem~\ref{construction}]
Let $\beta=\eta+df$. It is invariant. Let $N$ be as in Lemma~\ref{path} for $\beta$ and $\theta_0$, and put
\[
\beta_t=(1-u)^2\beta+Nu(1-u)\,\theta_0+u^2\theta,\qquad u=\chi(t).
\]
The form $\beta_t$ is smooth in $t$ and the point, and it is invariant, since the coefficients of the combination depend only on $t$. Moreover $\beta_t=\beta$ for $t\le0$, $\beta_t=\theta$ for $t\ge1$, and $\J(\beta_t)>0$ for all $t$ by Lemma~\ref{path}. Let $\Psi$ be the map of Lemma~\ref{gray}. Then $\Psi^*\theta=\mu\beta$ with $\mu>0$. The function $\mu$ is smooth, since it is the quotient of $(\Psi^*\theta)(\curl\beta)$ by $\beta\cdot\curl\beta$, which has no zero. Lemma~\ref{reeb} with $f_1=-f$ gives a smooth equivariant map $\Phi$ with $\Phi^*\beta=\beta-df=\eta$. Let
\[
g=\Psi\circ\Phi,\qquad\rho=\mu\circ\Phi,\qquad V=(0,0,f).
\]
Then $g$ and $V$ are smooth, $g$ is equivariant, $\rho$ is smooth and positive, and
\begin{equation}\label{gtheta}
g^*\theta=\rho\,\eta .
\end{equation}
We show that $(g,V)$ is a fixed-scale pair. We have just seen (a), and (b) holds since $f$ is invariant. By \eqref{gtheta} and (i), $\theta(\partial_sg)=\rho\,\eta(\partial_s)=0$, which is (c).

\emph{The determinant.} Adding $aV$ to $g$ changes neither the first component of $g$ nor the derivatives of the first two components, so $(g+aV)^*\theta=g^*\theta+a\,df$. Since $\J(\theta)=1$, Lemma~\ref{forms}(iii) and~(i) give
\[
\det D(g+aV)=\J(g^*\theta+a\,df)=P+aW,\qquad P=\J(g^*\theta),\quad W=-df\cdot\curl(g^*\theta).
\]
By \eqref{gtheta} and Lemma~\ref{forms}(ii), $P=\rho^2\J(\eta)$. At a point where $\eta=0$ we have $\J(\eta)=0$, so $P\ge0$ everywhere by (ii). Moreover, at such a point $d(\rho\eta)=\rho\,d\eta$, so
\[
W=-\rho\,df\cdot\curl\eta=\rho\,\J(\eta+df)>0
\]
by Lemma~\ref{forms}(i) and by (iii) for $\lambda=0$. So at every point $P>0$ or $W>0$.

\emph{Compactness.} The functions $P$ and $W$ are continuous. They are invariant by Lemma~\ref{forms}(vi), since $W=\J(g^*\theta+df)-P$. By Lemma~\ref{lattice}, $\max(P,W)$ has a minimum $m>0$, and there is $B\ge0$ with $|W|\le B$. Put
\[
\kappa=\frac m2,\qquad\tau_0=\min\Bigl(1,\frac m{2(B+1)}\Bigr),
\]
and let $0<a\le\tau_0$. Then $aB\le\frac m2$, and at every point $P\ge m$ or $W\ge m$. At a point with $P\ge m$ we get $P+aW\ge m-aB\ge\frac m2\ge\kappa a$. At a point with $W\ge m$ we get $P+aW\ge am\ge\kappa a$. This is (d).
\end{proof}

\section{An exact perturbation}\label{sec:pencil}

The following proposition gives condition (iii) of Theorem~\ref{construction} for $f=\delta\zeta$.

\begin{proposition}\label{pencil}
Let $\eta$ and $\theta_0$ be smooth invariant one-forms and let $\zeta$ be a smooth invariant function on $\R^3$ such that
\begin{enumerate}
\item $\J(\eta)\ge0$ and $\J(\theta_0)\ge0$,
\item $-d\zeta\cdot\curl\eta>0$ at every point where $\J(\eta)=0$,
\item $\J(\eta+\lambda\theta_0)>0$ for all $\lambda>0$, and
\item there is $m_2>0$ with $\M(\eta,\theta_0)\ge m_2$ at every point where $d\zeta\ne0$.
\end{enumerate}
Then there is $\delta>0$ such that $\J(\eta+\delta\,d\zeta+\lambda\theta_0)>0$ for all $\lambda\ge0$.
\end{proposition}

\begin{proof}
Put $S=-d\zeta\cdot\curl\eta$ and $X=-d\zeta\cdot\curl\theta_0$. By \eqref{quad} and Lemma~\ref{forms}(i),
\begin{equation}\label{expansion}
\J(\eta+\delta\,d\zeta+\lambda\theta_0)=\J(\eta)+\delta S+\lambda\bigl(\M(\eta,\theta_0)+\delta X\bigr)+\lambda^2\J(\theta_0).
\end{equation}
The functions $S=\J(\eta+d\zeta)-\J(\eta)$ and $X=\J(d\zeta+\theta_0)-\J(\theta_0)$ are continuous and invariant. By Lemma~\ref{lattice} there are $B_1,B_2\ge0$ with $|S|\le B_1$ and $|X|\le B_2$. Where $S\le0$ we have $\J(\eta)>0$, by (i) and (ii). Hence there is $m_1>0$ such that $\J(\eta)\ge m_1$ wherever $S\le0$: if the compact set $Q\cap\{S\le0\}$ is not empty, we take the minimum of $\J(\eta)$ on it, and otherwise we take $m_1=1$. This suffices, since every point is $\gamma q$ with $\gamma\in\Gamma$ and $q\in Q$, and $S$ and $\J(\eta)$ take the same values at $\gamma q$ and $q$. Put
\[
\delta=\min\Bigl(\frac{m_1}{2(B_1+1)},\ \frac{m_2}{2(B_2+1)}\Bigr).
\]
Then $\delta B_1\le\frac{m_1}2$ and $\delta B_2\le\frac{m_2}2$. Let $\lambda\ge0$, and consider a point.

If $d\zeta=0$ there, then $S=X=0$, and \eqref{expansion} is $\J(\eta+\lambda\theta_0)$. This is positive by (iii) if $\lambda>0$. If $\lambda=0$, it is positive by (i) and (ii), since $S=0$.

If $d\zeta\ne0$, then $\M(\eta,\theta_0)+\delta X\ge m_2-\frac{m_2}2>0$. If $S\le0$, then $\J(\eta)+\delta S\ge m_1-\frac{m_1}2>0$, and if $S>0$, then $\J(\eta)+\delta S>0$ by (i). So \eqref{expansion} is positive, since $\J(\theta_0)\ge0$.
\end{proof}

\section{The model in a disc}\label{sec:disc}

\subsection{The radial profile}
Recall the function $\chi$ from \eqref{chi}. We need three more properties.

\begin{lemma}\label{chilemma}
We have $\chi(u)=\frac12$ if and only if $u=\frac12$. Moreover $\chi'(\frac12)>0$, and there is $B\ge0$ with $\chi'(u)\le B$ for all $u\in\R$.
\end{lemma}

\begin{proof}
If $\chi(u)=\frac12$, then $e(u)=e(1-u)$. If $u\le0$, then $e(u)=0$ and $e(1-u)>0$, a contradiction. If $1-u\le0$, then $e(1-u)=0$ and $e(u)>0$, again a contradiction. So $u$ and $1-u$ are positive, and $1/u=1/(1-u)$, that is, $u=\frac12$. Conversely $\chi(\frac12)=\frac12$. Near $\frac12$ we can differentiate the formula with $e(u)=\exp(-1/u)$, which gives $\chi'(\frac12)>0$. The derivative is continuous, and it is zero outside $[0,1]$, so it has an upper bound.
\end{proof}

\begin{lemma}\label{profile}
There are a smooth nondecreasing function $w\colon\R\to[0,1]$ and numbers $c_0>0$ and
\[
0<r_1<r_a<r_a'<r_b'<r_b<\tfrac18
\]
such that
\begin{enumerate}
\item $w(r)=0$ for $r\le r_1$ and $w(r)=1$ for $r\ge\frac18$,
\item $r\,w'(r)\le\frac1{64}$ for $r>0$,
\item $w'(r)\ge c_0$ for $r_a\le r\le r_b$, and
\item if $w(r)=\frac12$, then $r_a'<r<r_b'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $B$ be as in Lemma~\ref{chilemma}, and let $\Lambda=64(B+1)$. Put $w(r)=0$ for $r\le0$ and
\[
w(r)=\chi\Bigl(1+\frac{\log(8r)}\Lambda\Bigr)\qquad\text{for }r>0.
\]
Let $r_1=\frac18e^{-\Lambda}$ and $r_*=\frac18e^{-\Lambda/2}$, so that $0<r_1<r_*<\frac18$. The argument of $\chi$ is at most $0$ for $0<r\le r_1$ and at least $1$ for $r\ge\frac18$. This gives (i). The function $w$ is zero near every $r<r_1$ and given by a smooth formula near every $r\ge r_1$, so it is smooth. It is nondecreasing, since $\chi$ and the logarithm are. For $r>0$ we have $r\,w'(r)=\chi'(1+\log(8r)/\Lambda)/\Lambda\le B/\Lambda\le\frac1{64}$. By Lemma~\ref{chilemma}, $w(r)=\frac12$ only if $\log(8r)=-\Lambda/2$, that is, $r=r_*$, and $w'(r_*)>0$. Let $c_0=\frac12w'(r_*)$. By continuity there is $\eps>0$ such that $w'(r)>c_0$ for $|r-r_*|<\eps$. Let $d=\frac12\min(\eps,\,r_*-r_1,\,\frac18-r_*)$, and put
\[
r_a=r_*-d,\qquad r_a'=r_*-\tfrac d2,\qquad r_b'=r_*+\tfrac d2,\qquad r_b=r_*+d .
\]
The numbers have the required order by the choice of $d$. Since $d<\eps$, we get (iii), and (iv) holds since $r_a'<r_*<r_b'$.
\end{proof}

We fix $w$ and these numbers.

\subsection{The model forms}
In this section the coordinates on $\R^3$ are called $(x,v,\sigma)$. Let $r=(x^2+v^2)^{1/2}$, and for $r>0$ let
\begin{equation}\label{zs}
z=\frac{x\cos\sigma+v\sin\sigma}r,\qquad\bar s=\frac{x\sin\sigma-v\cos\sigma}r .
\end{equation}
If $x+iv=re^{i\phi}$ and $\psi=\sigma-\phi$, then $z=\cos\psi$ and $\bar s=\sin\psi$. Expanding \eqref{zs}, we get $r^2(z^2+\bar s^2)=(x^2+v^2)(\cos^2\sigma+\sin^2\sigma)=r^2$, so $z^2+\bar s^2=1$. Below, $w$ and $w'$ are taken at $r$. The model forms are
\begin{equation}\label{model}
\begin{gathered}
\eta_D=\mathcal P\,dx+\mathcal Q\,dv,\qquad\theta_D=\frac{wv}{2r^2}\,dx-\frac{wx}{2r^2}\,dv+d\sigma,\\
\mathcal P=-\sin\sigma+\frac wr\Bigl(\frac{\bar s\,(z+\frac12)\,x}{1-w/2}+(z+2z^2-1)\,v\Bigr),\\
\mathcal Q=\cos\sigma+\frac wr\Bigl(\frac{\bar s\,(z+\frac12)\,v}{1-w/2}-(z+2z^2-1)\,x\Bigr).
\end{gathered}
\end{equation}
For $r<r_1$ we have $w=0$, and we read the formulas as
\begin{equation}\label{axis}
\eta_D=-\sin\sigma\,dx+\cos\sigma\,dv,\qquad\theta_D=d\sigma\qquad(r<r_1).
\end{equation}
Where $r\ge r_1$, we have $r>0$ and $1-w/2\ne0$, since $w\le1$. So $\eta_D$ and $\theta_D$ are smooth on $\R^3$.

\begin{lemma}\label{discdensities}
For $r<r_1$ we have $\J(\eta_D+\lambda\theta_D)=1$ for all $\lambda\in\R$, and $\J(\theta_D)=0$. For $r\ge r_1$,
\begin{gather*}
\J(\eta_D)=\frac{(1-2w)^2+w(1-w)(1-z)^2(2+z)}{1-w/2},\qquad\J(\theta_D)=\frac{w'}{2r},\\
\M(\eta_D,\theta_D)=w'\,(z+2z^2-1).
\end{gather*}
\end{lemma}

\begin{proof}
For $r<r_1$ we use \eqref{curl} and \eqref{axis}. We have
\[
\curl(-\sin\sigma\,dx+\cos\sigma\,dv+\lambda\,d\sigma)=(\sin\sigma,-\cos\sigma,0),
\]
and the value of the form on this vector is $-\sin^2\sigma-\cos^2\sigma=-1$. Also $\curl d\sigma=0$.

Now let $r>0$. Consider the polar map $\Pi(r,\phi,\psi)=(r\cos\phi,\,r\sin\phi,\,\psi+\phi)$, whose Jacobian determinant is $r$. Every point with $r>0$ is in its image. Put
\[
D=1-\frac w2,\qquad A=\frac{\sin\psi\,(w\cos\psi-(1-w))}D,\qquad B=(1-w)\cos\psi-w(2\cos^2\psi-1).
\]
Inserting $x=r\cos\phi$, $v=r\sin\phi$, $\sigma=\psi+\phi$, $z=\cos\psi$ and $\bar s=\sin\psi$ into \eqref{model}, we get
\begin{equation}\label{polar}
\Pi^*\eta_D=A\,dr+rB\,d\phi,\qquad\Pi^*\theta_D=D\,d\phi+d\psi .
\end{equation}
We apply \eqref{curl} in the coordinates $(r,\phi,\psi)$ and write subscripts for partial derivatives. Since $A$, $B$ and $D$ do not depend on $\phi$,
\[
\curl(\Pi^*\eta_D)=\bigl(-rB_\psi,\ A_\psi,\ (rB)_r\bigr),\qquad\curl(\Pi^*\theta_D)=(0,0,D_r)=\bigl(0,0,-\tfrac12w'\bigr),
\]
and $(rB)_r=B-rw'(\cos\psi+2\cos^2\psi-1)$. Therefore
\begin{align*}
\J(\Pi^*\eta_D)&=r\,(AB_\psi-BA_\psi),\qquad\J(\Pi^*\theta_D)=\tfrac12w',\\
\M(\Pi^*\eta_D,\Pi^*\theta_D)&=-\bigl(DA_\psi+B-rw'(\cos\psi+2\cos^2\psi-1)\bigr).
\end{align*}
By Lemma~\ref{forms}(iii), applied to $\eta_D$, $\theta_D$ and $\eta_D+\theta_D$, these are $r$ times the densities of the model forms at the image point. We have
\[
DA_\psi=\cos\psi\,\bigl(w\cos\psi-(1-w)\bigr)-w\sin^2\psi,\qquad B_\psi=-(1-w)\sin\psi+4w\cos\psi\sin\psi .
\]
Using $\cos^2\psi+\sin^2\psi=1$, we obtain
$DA_\psi=-B$ and
\[
D\,(AB_\psi-BA_\psi)=(1-2w)^2+w(1-w)(1-z)^2(2+z),
\]
and the formulas follow.
\end{proof}

\begin{lemma}\label{discprops}
\begin{enumerate}
\item We have $\J(\eta_D)\ge0$ and $\J(\theta_D)\ge0$ everywhere.
\item If $\J(\eta_D)=0$ at a point, then $r\ge r_1$, $w=\frac12$, $z=1$ and $\bar s=0$ there, and $\eta_D=0$ at this point.
\item We have $\J(\eta_D+\lambda\theta_D)>0$ everywhere for all $\lambda>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $r<r_1$ everything follows from Lemma~\ref{discdensities}. Let $r\ge r_1$. We have $0\le w\le1$, $w'\ge0$ and $-1\le z\le1$.

(i) Let $N$ be the numerator in the formula for $\J(\eta_D)$. Both of its terms are nonnegative, and $0<1-w/2\le1$, so $0\le N\le\J(\eta_D)$. Also $\J(\theta_D)=w'/(2r)\ge0$.

(ii) If $\J(\eta_D)=0$, then both terms of the numerator are zero. The first one gives $w=\frac12$, and then the second one gives $(1-z)^2(2+z)=0$, so $z=1$ and $\bar s=0$. By \eqref{zs}, $x=r\cos\sigma$ and $v=r\sin\sigma$, and \eqref{model} gives $\mathcal P=-\sin\sigma+\frac vr=0$ and $\mathcal Q=\cos\sigma-\frac xr=0$.

(iii) Let $n=z+2z^2-1$. Expanding the density as in \eqref{quad}, we get from Lemma~\ref{discdensities}
\[
\J(\eta_D+\lambda\theta_D)=\J(\eta_D)+\lambda w'n+\lambda^2\frac{w'}{2r}.
\]
Suppose first that $n\ge0$. Then all terms are nonnegative, and the sum is positive if $\J(\eta_D)>0$. If $\J(\eta_D)=0$, then $w=\frac12$ and $z=1$ by (ii), so $n=2$, and $w'\ge c_0>0$ by Lemma~\ref{profile}(iii) and~(iv). So the second term is positive.

Suppose now that $n<0$. Then $z<\frac12$, so $(1-z)^2(2+z)\ge\frac58$. Since $\J(\eta_D)\ge N$, we get
\[
\J(\eta_D)\ge(1-2w)^2+\tfrac58w(1-w)\ge\tfrac1{16}.
\]
Also $n=2(z+\frac14)^2-\frac98$, so $-\frac98\le n<0$ and $n^2\le2$. Hence $rw'n^2\le\frac1{32}$ by Lemma~\ref{profile}(ii), and
\[
2r\,\J(\eta_D+\lambda\theta_D)=2r\,\J(\eta_D)+w'(\lambda+rn)^2-r\cdot rw'n^2\ge\frac r8-\frac r{32}>0 .\qedhere
\]
\end{proof}

\subsection{The function \texorpdfstring{$\zeta$}{zeta} in a disc}
For $r>0$ let
\begin{equation}\label{zeta}
\zeta_D=k(r)\,\chi\bigl(z-\tfrac34\bigr)\,\bar s,\qquad k(r)=\chi(r-r_a)\,\chi(r_b-r).
\end{equation}
Then $k(r)>0$ exactly for $r_a<r<r_b$. We put $\zeta_D=0$ for $r=0$. Since $\zeta_D=0$ for $r\le r_a$, the function $\zeta_D$ is smooth on $\R^3$.

\begin{lemma}\label{discsmoothing}
\begin{enumerate}
\item At every point where $d\zeta_D\ne0$ we have $\M(\eta_D,\theta_D)\ge\frac78c_0$.
\item At every point where $\J(\eta_D)=0$ we have $-d\zeta_D\cdot\curl\eta_D>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\zeta_D\ne0$ at a point, then the point is in the closed set where
\[
r_a\le r\le r_b\qquad\text{and}\qquad x\cos\sigma+v\sin\sigma\ge\tfrac34r .
\]
Outside this set $\zeta_D$ is zero near every point, so $d\zeta_D=0$. Hence if $d\zeta_D\ne0$, then $r_a\le r\le r_b$ and $z\ge\frac34$. So $w'\ge c_0$ by Lemma~\ref{profile}(iii), and $z+2z^2-1\ge\frac78$. Now use Lemma~\ref{discdensities}.

(ii) By Lemma~\ref{discprops}(ii), $r\ge r_1$, $w=\frac12$, $z=1$ and $\bar s=0$ at the point. By Lemma~\ref{profile}(iii) and~(iv), $w'\ge c_0$ and $k(r)>0$. We use the polar map $\Pi$ and the functions $A$ and $B$ from the proof of Lemma~\ref{discdensities}. Let $(r,\phi,\psi)$ with $r>0$ be a point that $\Pi$ maps to the given point. Near it we have $Z:=\zeta_D\circ\Pi=k(r)\,\chi(\cos\psi-\frac34)\sin\psi$. At $(r,\phi,\psi)$, where $\cos\psi=1$ and $\sin\psi=0$, the derivative of $Z$ in $\phi$ is zero, and its derivative in $\psi$ is $k(r)\chi(\frac14)$. At this point also $B_\psi=0$ and $B=0$, so $\curl(\Pi^*\eta_D)=(0,A_\psi,-2rw')$. Hence
\[
-dZ\cdot\curl(\Pi^*\eta_D)=2r\,w'\,k(r)\,\chi(\tfrac14)>0 .
\]
Moreover $\J(\Pi^*\eta_D)=r(AB_\psi-BA_\psi)=0$ there, and $\J(\eta_D)=0$ at the given point. So by Lemma~\ref{forms}(i) the left-hand side above is $\J(\Pi^*\eta_D+dZ)$, and $-d\zeta_D\cdot\curl\eta_D=\J(\eta_D+d\zeta_D)$ at the given point. Near $(r,\phi,\psi)$ we have $\Pi^*(\eta_D+d\zeta_D)=\Pi^*\eta_D+dZ$, so Lemma~\ref{forms}(iii) gives
\[
r\,\bigl(-d\zeta_D\cdot\curl\eta_D\bigr)=-dZ\cdot\curl(\Pi^*\eta_D)>0,
\]
where the left-hand side is taken at the given point. Since $r>0$, this proves (ii).
\end{proof}

\section{The global forms}\label{sec:glue}

\subsection{The phase}
For $c,y\in\R$ let
\[
x=c-\lfloor c\rfloor-\tfrac12,\qquad v=y-\pi\lfloor y/\pi\rfloor-\tfrac\pi2,\qquad r=(x^2+v^2)^{1/2}.
\]
These are functions of $(c,y)$. The pair $(x,v)$ is the position of $(c,y)$ relative to the centre of the cell
\[
\bigl[k,k+1\bigr)\times\bigl[\pi n,\pi(n+1)\bigr),\qquad k=\lfloor c\rfloor,\quad n=\lfloor y/\pi\rfloor,
\]
that contains it. We have $-\frac12\le x<\frac12$ and $-\frac\pi2\le v<\frac\pi2$. The function $r$ is continuous on $\R^2$, since $x^2=(c-\lfloor c\rfloor-\frac12)^2$ and $v^2$ are continuous. If $r<\frac5{16}$ at a point, then $|x|<\frac12$ and $|v|<\frac\pi2$, so $k$ and $n$ are constant near this point.

\begin{lemma}\label{phase}
There is a function $U\colon\R^2\to\C$ with the following properties.
\begin{enumerate}
\item Where $r>0$, $U$ is smooth and $|U|=1$.
\item We have $U(c+1,y)=e^{-2iy}U(c,y)$ and $U(c,y+\pi)=U(c,y)$ for all $c$ and $y$.
\item Where $0<r<\frac5{16}$, we have $U(c,y)=e^{-2iky}\,\dfrac{x-iv}r$ with $k=\lfloor c\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $p(X)=\chi(2X-\frac12)$ and $\varrho=\chi\bigl(\frac1{11}(36-256r^2)\bigr)$. Then $\varrho=1$ for $r<\frac5{16}$ and $\varrho=0$ for $r\ge\frac38$. Let
\[
\Theta_0(X,y)=-(1-p(X))-p(X)\,e^{-2iy},\qquad
\Theta=e^{-2iky}\bigl((1-\varrho)\,\Theta_0(c-k,y)+\varrho\,(x-iv)\bigr),
\]
and let $U=\Theta/|\Theta|$ where $\Theta\ne0$, and $U=0$ where $\Theta=0$.

\emph{Zeros.} We show that $\Theta\ne0$ if $r>0$. Since $v=y-\pi n-\frac\pi2$, we have $e^{-2iy}=-e^{-2iv}$. So, with $p=p(c-k)=\chi(2x+\frac12)$,
\[
e^{2iky}\,\Theta=(1-\varrho)\bigl(-(1-p)+p\,e^{-2iv}\bigr)+\varrho\,(x-iv).
\]
Suppose that this is zero. If $\varrho=0$, then the real and imaginary parts give
\[
p\cos2v=1-p,\qquad p\sin2v=0.
\]
Squaring and adding, we get $p^2=(1-p)^2$, so $p=\frac12$, and $x=0$ by Lemma~\ref{chilemma}. Then $\cos2v=1$, and since $-\pi\le2v<\pi$, this gives $v=0$. So $r=0$. If $\varrho>0$, then $r<\frac38$, so $|v|<\frac38$. The imaginary part is $-\bigl((1-\varrho)\,p\sin2v+\varrho v\bigr)$. If $v\ne0$, then $\sin2v$ has the sign of $v$, and the imaginary part is not zero. So $v=0$, and the real part is $(1-\varrho)(2p-1)+\varrho x$. Since $\chi$ is nondecreasing and $\chi(\frac12)=\frac12$, the number $2p-1$ is at least $0$ if $x>0$ and at most $0$ if $x<0$. So $x=0$, and $r=0$.

\emph{Smoothness.} For fixed integers $k$ and $n$, let $\Theta_{k,n}$ be the function on $\R^2$ given by the formulas above with these $k$ and $n$ in place of the floors. It is smooth. We show that $\Theta=\Theta_{k,n}$ on the open set
\[
k-\tfrac18<c<k+1,\qquad\pi n-\tfrac18<y<\pi n+\pi .
\]
These sets cover the plane, and $\Theta\ne0$ where $r>0$, so this proves that $U$ is smooth there. Let $(c,y)$ be in this set. If $c\ge k$ and $y\ge\pi n$, then $k$ and $n$ are the floors. If $c\ge k$ and $y<\pi n$, then the floors are $k$ and $n-1$. For both $n$ and $n-1$ we have $|v|\ge\frac38$, so $\varrho=0$, and the formula does not depend on $n$. If $c<k$, then $\lfloor c\rfloor=k-1$. For both $k$ and $k-1$ we have $|x|\ge\frac38$, so $\varrho=0$. Moreover $p(c-k)=0$ and $p(c-k+1)=1$, so the two formulas give $-e^{-2iky}$ and $-e^{-2i(k-1)y}e^{-2iy}$, which are equal.

\emph{Periodicity.} If we replace $c$ by $c+1$, then $k$ increases by $1$, and $x$, $v$ and $c-k$ do not change. So $\Theta$ is multiplied by $e^{-2iy}$, which has absolute value $1$. If we replace $y$ by $y+\pi$, then $v$, $e^{-2iy}$ and $e^{-2iky}$ do not change, since $k$ is an integer, and neither does $\Theta$. The same holds for $U$, also where $\Theta=0$.

\emph{Near the centres.} If $0<r<\frac5{16}$, then $\varrho=1$ and $\Theta=e^{-2iky}(x-iv)$, whose absolute value is $r$.
\end{proof}

\subsection{The exterior forms}

\begin{lemma}\label{exterior}
Let $O\subset\R^2$ be open, and let $U\colon O\to\C$ be smooth with $|U|=1$. Put $F(c,y,s)=e^{2is}\,U(c,y)$ and
\[
\eta_U=\im F\,dc-\re F\,dy,\qquad\theta_U=\tfrac12\im(\bar U\,U_c)\,dc+\tfrac12\im(\bar U\,U_y)\,dy+ds
\]
on $O\times\R$. Then $\J(\eta_U)=2$, $\J(\theta_U)=0$ and $\M(\eta_U,\theta_U)=0$.
\end{lemma}

\begin{proof}
Differentiating $|U|^2=1$, we see that $U_c=i\kappa_1U$ and $U_y=i\kappa_2U$ with real functions $\kappa_1$ and $\kappa_2$. Hence
\[
F_s=2iF,\qquad F_c=i\kappa_1F,\qquad F_y=i\kappa_2F,\qquad\theta_U=\tfrac12\kappa_1\,dc+\tfrac12\kappa_2\,dy+ds.
\]
The first two components of $\curl\eta_U$ are $(\re F)_s=-2\im F$ and $(\im F)_s=2\re F$, so $\eta_U\cdot\curl\eta_U=-2|F|^2=-2$. The coefficients of $dc$ and $dy$ in $\theta_U$ do not depend on $s$. So Lemma~\ref{forms}(v) and the symmetry of the second derivatives of $U$ give
\[
\J(\theta_U)=\tfrac12\bigl(\im(\bar UU_c)\bigr)_y-\tfrac12\bigl(\im(\bar UU_y)\bigr)_c=\tfrac12\im(\bar U_yU_c-\bar U_cU_y),
\]
and this is $0$, as we see by inserting $U_c=i\kappa_1U$ and $U_y=i\kappa_2U$.

For the mixed density, the first two components of $\curl\theta_U$ are $0$, and $\eta_U$ has no $ds$ component, so $\eta_U\cdot\curl\theta_U=0$. The last component of $\curl\eta_U$ is $-(\re F)_c-(\im F)_y=\kappa_1\im F-\kappa_2\re F$, and
\[
\theta_U\cdot\curl\eta_U=\tfrac12\kappa_1(-2\im F)+\tfrac12\kappa_2(2\re F)+\kappa_1\im F-\kappa_2\re F=0. \qedhere
\]
\end{proof}

\subsection{Gluing}
Let $U$ be as in Lemma~\ref{phase}, and let $F$, $\eta_U$ and $\theta_U$ be as in Lemma~\ref{exterior} on the open set where $r>0$. For $p=(c,y,s)$ let $k,n,x,v$ and $r$ be as above, and let
\[
\cell(p)=(x,\,v,\,s-ky).
\]
Write $\theta_D=\mathcal A\,dx+\mathcal B\,dv+d\sigma$. Where $r<\frac14$, we put
\begin{equation}\label{inside}
\eta=(\mathcal P\circ\cell)\,dc+(\mathcal Q\circ\cell)\,dy,\qquad\theta_0=(\mathcal A\circ\cell)\,dc+(\mathcal B\circ\cell-k)\,dy+ds,\qquad\zeta=\zeta_D\circ\cell .
\end{equation}
Where $r\ge\frac14$, we put $\eta=\eta_U$, $\theta_0=\theta_U$ and $\zeta=0$.

\begin{lemma}\label{gluing}
\begin{enumerate}
\item Near a point with $r<\frac14$, let $k$ and $n$ be the floors at this point, and let
\[
\cell_{k,n}(c,y,s)=\bigl(c-k-\tfrac12,\ y-\pi n-\tfrac\pi2,\ s-ky\bigr).
\]
Then $\eta=\cell_{k,n}^*\eta_D$, $\theta_0=\cell_{k,n}^*\theta_D$ and $\zeta=\zeta_D\circ\cell_{k,n}$ near this point.
\item Near a point with $r>\frac18$ we have $\eta=\eta_U$, $\theta_0=\theta_U$ and $\zeta=0$.
\item The forms $\eta$ and $\theta_0$ and the function $\zeta$ are smooth and invariant.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Near the point, $r<\frac14$ and the floors are constant. So $\cell=\cell_{k,n}$, and the pullback of $d\sigma$ is $ds-k\,dy$.

(ii) We show that the formulas in \eqref{inside} agree with $\eta_U$, $\theta_U$ and $0$ where $\frac18<r<\frac5{16}$. There $w(r)=1$. Let $\sigma=s-ky$. By Lemma~\ref{phase}(iii),
\[
F=e^{2is}\,U=e^{2i\sigma}\,\frac{x-iv}r .
\]
Inserting \eqref{zs} and $w=1$ into \eqref{model} and using $x^2+v^2=r^2$ and $\cos^2\sigma+\sin^2\sigma=1$, we get
\[
\mathcal P\circ\cell=\frac{x\sin2\sigma-v\cos2\sigma}r=\im F,\qquad\mathcal Q\circ\cell=-\frac{x\cos2\sigma+v\sin2\sigma}r=-\re F .
\]

For $\theta_0$, write $U=\frac1r\,U_1$ with $U_1=e^{-2iky}(x-iv)$. Since $\frac1r$ is real, $\im(\bar U\,U_c)=r^{-2}\im(\bar U_1\,\partial_cU_1)$, and the same holds for $y$. Here $k$ and $n$ are constant near every point, so $\partial_cU_1=e^{-2iky}$ and $\partial_yU_1=e^{-2iky}(-2ik(x-iv)-i)$. Hence
\[
\tfrac12\im(\bar U\,U_c)=\frac v{2r^2}=\mathcal A\circ\cell,\qquad\tfrac12\im(\bar U\,U_y)=-k-\frac x{2r^2}=\mathcal B\circ\cell-k .
\]
Finally $\zeta_D=0$ for $r\ge r_b$, and $r_b<\frac18$.

(iii) Smoothness follows from (i), (ii) and the smoothness of the model forms, of $\zeta_D$ and of $U$. A form $P\,dc+Q\,dy+R\,ds$ is invariant if
\begin{equation}\label{invcomp}
P(\gamma p)=P(p),\qquad R(\gamma p)=R(p),\qquad Q(\gamma p)+\gamma_1R(\gamma p)=Q(p)
\end{equation}
for all $\gamma\in\Gamma$ and $p\in\R^3$. Let $\gamma=(k',2\pi l,2\pi j)\in\Gamma$ and $p=(c,y,s)$. Passing from $p$ to $\gamma p$, the numbers $x$, $v$ and $r$ do not change, $k$ increases by $k'$, and $s-ky$ changes by $2\pi(j-kl-k'l)$, which is a multiple of $2\pi$. The model forms and $\zeta_D$ are $2\pi$-periodic in $\sigma$, so \eqref{invcomp} holds where $r<\frac14$, and $\zeta$ is invariant. Lemma~\ref{phase}(ii) gives
\[
U(c+k',\,y+2\pi l)=e^{-2ik'y}\,U(c,y).
\]
Hence $F(\gamma p)=F(p)$, since $s$ is replaced by $s+2\pi j+k'y$. Differentiating, and using $|U|=1$, we see that $\im(\bar U\,U_c)$ does not change, and that $\frac12\im(\bar U\,U_y)$ decreases by $k'$. So \eqref{invcomp} holds where $r\ge\frac14$.
\end{proof}

\begin{proposition}\label{global}
The forms $\eta$ and $\theta_0$ and the function $\zeta$ have the following properties at every point of $\R^3$.
\begin{enumerate}
\item We have $\J(\eta)>0$ or $\eta=0$.
\item If $\J(\eta)=0$, then $-d\zeta\cdot\curl\eta>0$.
\item We have $\J(\eta+\lambda\theta_0)>0$ for all $\lambda>0$, and $\J(\theta_0)\ge0$.
\item If $d\zeta\ne0$, then $\M(\eta,\theta_0)\ge\frac78c_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Consider a point $p$ with $r<\frac14$. By Lemma~\ref{gluing}(i), $\eta$, $\theta_0$ and $\zeta$ are near $p$ the pullbacks of the model under an affine map $\cell_{k,n}$, whose determinant is $1$. So by Lemma~\ref{forms}(iii) the numbers $\J(\eta+\lambda\theta_0)$ and $\J(\theta_0)$ at $p$ are those of the model at $\cell(p)$. The same holds for $\M(\eta,\theta_0)=\J(\eta+\theta_0)-\J(\eta)-\J(\theta_0)$ and for $-d\zeta\cdot\curl\eta=\J(\eta+d\zeta)-\J(\eta)$. If $\eta_D=0$ at $\cell(p)$, then $\eta=0$ at $p$, and if $d\zeta\ne0$ at $p$, then $d\zeta_D\ne0$ at $\cell(p)$. Hence (i) to (iv) follow from Lemmas~\ref{discprops} and~\ref{discsmoothing}.

Consider a point with $r\ge\frac14$. By Lemma~\ref{gluing}(ii), $\eta=\eta_U$, $\theta_0=\theta_U$ and $\zeta=0$ near this point. By Lemma~\ref{exterior}, $\J(\eta)=2$ and $\J(\theta_0)=0$ there, and for $\lambda>0$
\[
\J(\eta+\lambda\theta_0)=\J(\eta_U)+\lambda\M(\eta_U,\theta_U)+\lambda^2\J(\theta_U)=2 .
\]
Moreover $d\zeta=0$.
\end{proof}

\section{Proof of the existence theorem}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{existence}]
Let $\eta$, $\theta_0$ and $\zeta$ be as in Section~\ref{sec:glue}. They are smooth and invariant by Lemma~\ref{gluing}(iii). By Proposition~\ref{global}(i), $\J(\eta)\ge0$. So by Proposition~\ref{global} they satisfy the hypotheses of Proposition~\ref{pencil} with $m_2=\frac78c_0$. Let $\delta$ be as in that proposition, and let $f=\delta\zeta$, which is smooth and invariant. We check the conditions of Theorem~\ref{construction} for $\eta$, $\theta_0$ and $f$. The form $\eta$ has no $ds$ component, which is (i). Condition (ii) is Proposition~\ref{global}(i), and (iii) is Proposition~\ref{pencil}. The coefficients of $dc$ and $dy$ in $\theta_0$ do not depend on $s$, and the coefficient of $ds$ is $1$. So $\M(\theta_0,\theta)=1+\J(\theta_0)\ge1$ by Lemma~\ref{forms}(v) and Proposition~\ref{global}(iii), which gives (iv). By Theorem~\ref{construction} there is a fixed-scale pair, and Theorem~\ref{existence} holds by Proposition~\ref{reduction}.
\end{proof}

\section{Left-invariant fields and cut-off functions}\label{sec:fields}

Sections~\ref{sec:fields} to~\ref{sec:endpoint} prove Theorem~\ref{endpoint}. They use Section~\ref{sec:metrics}, but not Sections~\ref{sec:conj} to~\ref{sec:proof}, and their notation is independent of those sections.

We write points of $\Hei$ as $p=(x,y,t)$, and $|p|_\infty$ for the largest absolute value of the coordinates. We also use the maximum norm $|\cdot|_\infty$ on $\R^2$. Let $\Leb^3$ and $\Leb^2$ be the Lebesgue measures on $\R^3$ and $\R^2$, and let $B(q,r)$ be the closed ball with centre $q$ and radius $r$ for $\dc$. Integrals without a measure are taken with respect to $\Leb^3$. A \emph{test function} is a smooth function $\R^3\to\R$ with compact support. For $w=(w_1,w_2,w_3)\in\R^3$ and a differentiable function $\psi$ on $\R^3$, let
\[
(D_w\psi)(p)=D\psi_p\bigl(w_1,\ w_2,\ w_3+\tfrac12(xw_2-yw_1)\bigr)\qquad\text{at }p=(x,y,t)
\]
be the derivative of $\psi$ along the left-invariant field \eqref{frame} with value $w$ at $e$. We write $X$, $Y$ and $\partial_t$ for $D_w$ with $w=(1,0,0)$, $(0,1,0)$ and $(0,0,1)$. We call $w$ horizontal if $w_3=0$. For $g\in\Hei$, let $R_g(p)=pg$ be the right translation by $g$.

\begin{lemma}\label{fields}
Let $\psi$ be a test function, let $w=(w_1,w_2,w_3)\in\R^3$ and $g=(g_1,g_2,g_3)\in\Hei$.
\begin{enumerate}
\item Left and right translations preserve $\Leb^3$. We have $D_w(\psi(g\,\cdot))=(D_w\psi)(g\,\cdot)$ and
\[
D_w(\psi\circ R_g)=(D_w\psi)\circ R_g+(w_1g_2-w_2g_1)\,(\partial_t\psi)\circ R_g .
\]
In particular $D_w(\psi\circ R_{sw})=(D_w\psi)\circ R_{sw}$ for $s\in\R$.
\item For $p\in\Hei$ and $s,s'\in\R$ we have $(p\cdot sw)\cdot s'w=p\cdot(s+s')w$, and the derivative of $s\mapsto\psi(p\cdot sw)$ is $(D_w\psi)(p\cdot sw)$.
\item If $w$ is horizontal and $r>0$, then $D_w(\psi\circ\delta_r)=r\,(D_w\psi)\circ\delta_r$. For every integrable function $F$ we have $\int F\circ\delta_r=r^{-4}\int F$.
\item $\int D_w\psi=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $R_g(p)=A(p)+g$ with the linear map $A(v)=(v_1,v_2,v_3+\frac12(v_1g_2-v_2g_1))$. The map $A$ is a shear, so it preserves $\Leb^3$ by Fubini's theorem, and so does $R_g$. It also sends the value of the field of $w$ at $p$ to its value at $pg$ plus $(0,0,w_1g_2-w_2g_1)$, and the chain rule gives the formula. For $g=sw$ the last term is zero. In the same way the left translation by $g$ is $p\mapsto A'(p)+g$ with $A'(v)=(v_1,v_2,v_3+\frac12(g_1v_2-g_2v_1))$, and $A'$ sends the value of the field at $p$ to its value at $gp$.

(ii) The first formula follows from \eqref{product}. The curve $s\mapsto p\cdot sw$ has as velocity the value of the field of $w$ at $p\cdot sw$.

(iii) The linear map $\delta_r$ has determinant $r^4$. It sends the value of the field of $w$ at $p$ to $r$ times its value at $\delta_r(p)$.

(iv) We have $(D_w\psi)(p)=D\psi_p(w)+\frac12(xw_2-yw_1)\,\partial_t\psi(p)$. Integration by parts shows that the integrals of both terms are zero, since $\frac12(xw_2-yw_1)$ does not depend on $t$.
\end{proof}

If $r>0$ and $\dc(q,p)\le r$, then
\begin{equation}\label{box}
\bigl|\delta_{1/r}(q^{-1}p)\bigr|_\infty\le2 .
\end{equation}
Indeed, $\dc(e,\delta_{1/r}(q^{-1}p))\le1$, and we apply Lemma~\ref{metrics}(ii) and $\dg\le\dc$. So $B(q,r)$ is a closed set in the image of the compact set $\{|v|_\infty\le2\}$ under the continuous map $v\mapsto q\,\delta_r(v)$. We use this for $r\ge1$, and it follows that all closed balls are compact.

Let $\chi\colon\R^3\to[0,1]$ be a fixed smooth function with $\chi(p)=1$ if $|p|_\infty\le2$ and $\chi(p)=0$ if $|p|_\infty\ge3$. For $q\in\Hei$ and $r>0$ let
\[
\chi_{q,r}(p)=\chi\bigl(\delta_{1/r}(q^{-1}p)\bigr).
\]

\begin{lemma}\label{bump}
The function $\chi_{q,r}$ is a test function with values in $[0,1]$, and it is $1$ on $B(q,r)$. We have $\int\chi_{q,r}=r^4\int\chi$, and $\int|D_w\chi_{q,r}|=r^3\int|D_w\chi|$ for horizontal $w$.
\end{lemma}

\begin{proof}
Let $\phi(p)=\delta_{1/r}(q^{-1}p)$, so that $\chi_{q,r}=\chi\circ\phi$. The map $\phi$ is smooth, and it is a homeomorphism with inverse $v\mapsto q\,\delta_r(v)$. So $\chi_{q,r}$ is smooth with compact support, and it is $1$ on $B(q,r)$ by \eqref{box}. By Lemma~\ref{fields}(i) and (iii), we have $D_w(\chi\circ\phi)=r^{-1}(D_w\chi)\circ\phi$, and $\int F\circ\phi=r^4\int F$ for integrable $F$.
\end{proof}

\section{The perimeter measure}\label{sec:perimeter}

For a metric space and $s>0$, let $\Hd^s$ be the Hausdorff measure of dimension $s$, without a normalizing constant. So $\Hd^s(A)$ is the limit for $\delta\to0$ of the infimum of $\sum_n(\diam A_n)^s$ over the countable covers of $A$ by sets $A_n$ of diameter at most $\delta$. On $\Hei$ we always use $\dc$. For $\R^2$ with the maximum norm, $\Hd^2=\Leb^2$. We use outer measures for sets that may not be measurable.

\subsection{An estimate by the Hausdorff measure of the boundary}
\begin{lemma}\label{disjoint}
Let $E\subset\Hei$ be open, let $w\in\R^3$, and let $\psi$ be a test function whose support does not meet $\partial E$. Then $\int_ED_w\psi=0$.
\end{lemma}

\begin{proof}
The set $K=\operatorname{supp}\psi\cap\overline E$ is compact and contained in $E$. Let $\zeta$ be a test function with support in $E$ that is $1$ on a neighbourhood of $K$. Near every point of $E$ the functions $\zeta\psi$ and $\psi$ agree. So $\int_ED_w\psi=\int_ED_w(\zeta\psi)=\int D_w(\zeta\psi)=0$ by Lemma~\ref{fields}(iv).
\end{proof}

\begin{lemma}\label{perbound}
Let $E\subset\Hei$ be open with $\Hd^3(\partial E)<\infty$. Then there is a constant $C\ge0$ such that
\[
\Bigl|\int_EX\varphi\Bigr|\le C\,\Hd^3(\partial E\cap W)\qquad\text{and}\qquad\Bigl|\int_EY\varphi\Bigr|\le C\,\Hd^3(\partial E\cap W)
\]
for every open set $W\subset\Hei$ and every test function $\varphi$ with support in $W$ and $|\varphi|\le1$.
\end{lemma}

\begin{proof}
Let $S=\partial E\cap W$, let $K=\partial E\cap\operatorname{supp}\varphi$, and let $\delta,\eps>0$. The set $K$ is a compact subset of $S$.

\emph{A finite cover.} There are finitely many points $q_i$ and radii $0<r_i\le\delta$ such that the open balls with centres $q_i$ and radii $r_i$ cover $K$ and $\sum_ir_i^3\le\Hd^3(S)+\eps$. Indeed, there are sets $A_0,A_1,\dots$ of diameters $d_n\le\delta/2$ that cover $S$ and satisfy $\sum_nd_n^3<\Hd^3(S)+\eps/2$, where the sum is over the non-empty sets $A_n$. Let $\eta=\min(\eps/2,(\delta/2)^3)$ and let $\rho_n>0$ be the number with $\rho_n^3=d_n^3+2^{-n-1}\eta$. Then $d_n<\rho_n\le\delta$. So for a point $q_n$ of a non-empty set $A_n$ the open ball with centre $q_n$ and radius $\rho_n$ contains $A_n$. Since $K$ is compact, finitely many of these balls cover it. For these indices $n$ we have $\sum_n\rho_n^3\le\sum_nd_n^3+\eta\le\Hd^3(S)+\eps$.

\emph{The cut-off function.} Let $s\colon\R\to[0,1]$ be a smooth function with $s(x)=0$ for $x\le0$ and $s(x)=1$ for $x\ge1$, and let $c$ be a bound for $|s'|$. Then $s(x)\le cx$ for $x\ge0$. Let $\beta=\sum_i\chi_{q_i,r_i}$ and $\zeta=s\circ\beta$. This is a test function, and it is $1$ on the union $U$ of the open balls, since $\beta\ge1$ there.

\emph{The estimate.} Let $D$ be $X$ or $Y$, and let $A$ be a bound for $|D\varphi|$. The support of $(1-\zeta)\varphi$ lies in $\operatorname{supp}\varphi$ and does not meet $U$. So it does not meet $\partial E$, and $\int_ED((1-\zeta)\varphi)=0$ by Lemma~\ref{disjoint}. Hence
\[
\int_ED\varphi=\int_ED(\zeta\varphi)=\int_E\zeta\,D\varphi+\int_E\varphi\,D\zeta .
\]
By Lemma~\ref{bump} and $r_i\le\delta$,
\begin{gather*}
\Bigl|\int_E\zeta\,D\varphi\Bigr|\le Ac\int\beta=Ac\int\chi\cdot\sum_ir_i^4\le Ac\,\delta\int\chi\cdot\sum_ir_i^3,\\
\Bigl|\int_E\varphi\,D\zeta\Bigr|\le c\sum_i\int|D\chi_{q_i,r_i}|=c\int|D\chi|\cdot\sum_ir_i^3 .
\end{gather*}
Therefore
\[
\Bigl|\int_ED\varphi\Bigr|\le\Bigl(c\int|D\chi|+Ac\,\delta\int\chi\Bigr)\bigl(\Hd^3(S)+\eps\bigr).
\]
We take $\delta=\eps=1/(k+1)$, let $k$ tend to infinity, and get the claim with $C=c\bigl(\int|X\chi|+\int|Y\chi|\bigr)$.
\end{proof}

\subsection{From the estimate to a measure}
\begin{proposition}\label{perimeter}
Let $E\subset\R^3$ be a Borel set, and let $b$ be a function that assigns a real number to each open subset of $\R^3$. Suppose that $|\int_EX\varphi|\le b(W)$ and $|\int_EY\varphi|\le b(W)$ for every open set $W$ and every test function $\varphi$ with support in $W$ and $|\varphi|\le1$. Then there are a finite Borel measure $\sigma$ on $\R^3$ and Borel functions $n_1,n_2\colon\R^3\to\R$ with $|n_1|,|n_2|\le1$ almost everywhere for $\sigma$ such that
\[
-\int_EX\varphi=\int\varphi\,n_1\,d\sigma\qquad\text{and}\qquad-\int_EY\varphi=\int\varphi\,n_2\,d\sigma
\]
for all test functions $\varphi$, and $\sigma(W)\le4\,b(W)$ for all open sets $W$.
\end{proposition}

\begin{proof}
Let $T(\varphi)=-\int_EX\varphi$ and $M=b(\R^3)$. This is linear in $\varphi$, and $|T(\varphi)|\le M\sup|\varphi|$.

\emph{Extension.} Let $f$ be a continuous function with compact support contained in an open set $W$, and let $\eps>0$. By convolution with a smooth function there is a test function $\varphi$ with support in $W$ and $|\varphi-f|\le\eps$. If $|\varphi-f|\le a$ and $|\varphi'-f|\le a'$ for test functions $\varphi$ and $\varphi'$, then $|T(\varphi)-T(\varphi')|\le M(a+a')$. So for test functions $\varphi_n$ with $|\varphi_n-f|\le\frac1{n+1}$ the numbers $T(\varphi_n)$ form a Cauchy sequence. Let $T(f)$ be its limit. Then $|T(\varphi)-T(f)|\le Ma$ for every $\varphi$ as above. This gives an extension of $T$ to a linear functional on the space $C_c(\R^3)$ of continuous functions with compact support, with $|T(f)|\le M\sup|f|$. Now let $|f|\le1$ and $|\varphi-f|\le\eps$, with the support of $\varphi$ in $W$. Then the function $(1+\eps)^{-1}\varphi$ has absolute value at most $1$. So $|T(\varphi)|\le(1+\eps)b(W)$ and $|T(f)|\le(1+\eps)b(W)+M\eps$. If $d=|T(f)|-b(W)$ were positive, we could take $\eps=d/(2(b(W)+M+1))$ and get $d\le(b(W)+M)\,\eps\le d/2$, a contradiction. So $|T(f)|\le b(W)$ for all $f\in C_c(\R^3)$ with support in $W$ and $|f|\le1$.

\emph{Positive and negative part.} For $f\ge0$ in $C_c(\R^3)$ let
\[
T^+(f)=\sup\{T(g):g\in C_c(\R^3),\ 0\le g\le f\}\qquad\text{and}\qquad T^-(f)=T^+(f)-T(f)\ge0 .
\]
The supremum is finite. We have $T^+(f_1+f_2)=T^+(f_1)+T^+(f_2)$. For ``$\le$'', let $0\le g\le f_1+f_2$ and split $g$ into $\min(g,f_1)\le f_1$ and $g-\min(g,f_1)\le f_2$. For ``$\ge$'', add a function between $0$ and $f_1$ to one between $0$ and $f_2$. Also $T^+(cf)=c\,T^+(f)$ for $c\ge0$. So $T^+$ and $T^-$ are additive and homogeneous for factors $c\ge0$. They extend to positive linear functionals on $C_c(\R^3)$ with the values $T^\pm(\max(f,0))-T^\pm(\max(-f,0))$, and by the Riesz--Markov--Kakutani theorem there are regular Borel measures $\mu^+$ and $\mu^-$ with $\int f\,d\mu^\pm=T^\pm(f)$ for $f\ge0$ in $C_c(\R^3)$. Hence $T(f)=\int f\,d\mu^+-\int f\,d\mu^-$ for all $f\in C_c(\R^3)$.

\emph{Bounds on open sets.} Let $K$ be a compact subset of an open set $W$, and let $f\in C_c(\R^3)$ have values in $[0,1]$, support in $W$, and the value $1$ on $K$. If $0\le g\le f$, then $g$ and $f-g$ have support in $W$ and values in $[0,1]$. So $T(g)\le b(W)$ and $T(g)-T(f)=-T(f-g)\le b(W)$. Hence $\mu^\pm(K)\le T^\pm(f)\le b(W)$, and $\mu^\pm(W)\le b(W)$ since $W$ is open and the measures are regular. In particular both measures are finite.

\emph{The measure $\sigma$.} In the same way we get finite measures $\nu^+$ and $\nu^-$ from $-\int_EY\varphi$. Let $\sigma=\mu^++\mu^-+\nu^++\nu^-$. The densities of these four measures with respect to $\sigma$ lie in $[0,1]$ almost everywhere. Let $n_1$ be the density of $\mu^+$ minus the one of $\mu^-$, and let $n_2$ be the density of $\nu^+$ minus the one of $\nu^-$. Then $|n_1|,|n_2|\le1$ almost everywhere for $\sigma$. For a test function $\varphi$ we have $\int\varphi\,n_1\,d\sigma=\int\varphi\,d\mu^+-\int\varphi\,d\mu^-=T(\varphi)$, and the same holds for $n_2$ and $Y$. The sum of the four bounds on open sets is $\sigma(W)\le4\,b(W)$.
\end{proof}

Now let $E\subset\Hei$ be open with $\Hd^3(\partial E)<\infty$, and let $C$ be as in Lemma~\ref{perbound}. We apply Proposition~\ref{perimeter} with $b(W)=C\,\Hd^3(\partial E\cap W)$. Let $\rho=|n_1|+|n_2|$, and let
\[
\mu=\rho\,\sigma,\qquad N_i=n_i/\rho\ \text{ where }\rho\ne0,\qquad N_i=0\ \text{ where }\rho=0 .
\]

\begin{lemma}\label{normal}
The measure $\mu$ is finite, the functions $N_1$ and $N_2$ are Borel functions with $|N_i|\le1$, and $|N_1|+|N_2|=1$ almost everywhere for $\mu$. For all test functions $\varphi$,
\begin{equation}\label{gauss}
-\int_EX\varphi=\int\varphi\,N_1\,d\mu\qquad\text{and}\qquad-\int_EY\varphi=\int\varphi\,N_2\,d\mu .
\end{equation}
For every set $S\subset\Hei$ we have $\mu(S)\le8C\,\Hd^3(S\cap\partial E)$.
\end{lemma}

\begin{proof}
Since $|n_i|\le\rho$, we have $|N_i|\le1$ and $n_i=\rho N_i$ everywhere, and we get \eqref{gauss} from Proposition~\ref{perimeter}. Where $\rho\ne0$, we have $|N_1|+|N_2|=1$, and the set where $\rho=0$ has measure zero for $\mu$. Almost everywhere for $\sigma$ we have $\rho\le2$, so $\mu\le2\sigma$, and $\mu$ is finite. Finally $\sigma(W)\le4C\,\Hd^3(W\cap\partial E)$ for open $W$. The restriction of $\Hd^3$ to $\partial E$ is a finite Borel measure on a metric space, so its value on $S$ is the infimum of its values on the open sets $W\supset S$. Hence $\mu(S)\le2\sigma(S)\le8C\,\Hd^3(S\cap\partial E)$.
\end{proof}

\subsection{Invariance}
\begin{lemma}\label{invariance}
Let $u\colon\R^3\to\R$ be locally integrable, and let $w\in\R^3$. Suppose that $\int u\,D_w\psi=0$ for all test functions $\psi$. Then for every $s\in\R$ we have $u(p\cdot sw)=u(p)$ for almost every $p$.
\end{lemma}

\begin{proof}
Let $\psi$ be a test function and $G(s)=\int u(p)\,\psi(p\cdot sw)\,dp$. We differentiate under the integral sign. This is allowed. Indeed, for $|s-s_0|\le1$ the functions $p\mapsto\psi(p\cdot sw)$ and $p\mapsto(D_w\psi)(p\cdot sw)$ vanish outside the compact set $K$ of the points $q\cdot(-s)w$ with $q\in\operatorname{supp}\psi$ and $|s-s_0|\le1$. Let $c$ be a bound for $|D_w\psi|$. Then the absolute value of the derivative of the integrand is at most $c\,|u|$ on $K$, and the derivative is zero outside $K$. Since $K$ is compact, $|u|$ is integrable on $K$. By Lemma~\ref{fields}(ii) and (i),
\[
G'(s)=\int u(p)\,(D_w\psi)(p\cdot sw)\,dp=\int u\,D_w(\psi\circ R_{sw})=0 .
\]
So $G$ is constant. Since right translations preserve $\Leb^3$,
\[
\int u(p\cdot sw)\,\psi(p)\,dp=\int u(p)\,\psi(p\cdot(-s)w)\,dp=G(-s)=G(0)=\int u\,\psi .
\]
This holds for every test function $\psi$, and the claim follows.
\end{proof}

\begin{lemma}\label{nonzero}
If $E$ is non-empty and bounded for the maximum norm, then the measure $\mu$ of Lemma~\ref{normal} is not zero.
\end{lemma}

\begin{proof}
Suppose that $\mu=0$. By \eqref{gauss}, $\int_EX\psi=0$ for all test functions $\psi$. We apply Lemma~\ref{invariance} to the indicator function of $E$ and to $w=(1,0,0)$. Let $R\ge0$ be such that $|p|_\infty\le R$ for all $p\in E$, and let $s=2R+1$. Let $V$ be a small open ball contained in $E$. If $p\in V$, then the first coordinate of $p\cdot sw$ is larger than $R$, so $p\cdot sw\notin E$. Hence $V$ has measure zero, which is not possible.
\end{proof}

\section{Densities}\label{sec:density}

\begin{lemma}\label{cover}
Let $\mathcal X$ be a metric space, let $\tau$ be a finite Borel measure on $\mathcal X$, let $a>0$ and $A\subset\mathcal X$. Suppose that for every $x\in A$ and every $\delta>0$ there is a radius $0<s<\delta$ such that the closed ball with centre $x$ and radius $s$ has measure $\tau(B(x,s))>as^3$. Then
\[
\Hd^3(A)\le\frac{512}a\,\tau(\mathcal X).
\]
\end{lemma}

\begin{proof}
Let $\delta>0$, and for each $x\in A$ choose $s_x<\delta$ as in the hypothesis. By Vitali's covering lemma there is a set $A'\subset A$ such that the balls $B(x,s_x)$ with $x\in A'$ are disjoint, and such that each ball $B(x,s_x)$ with $x\in A$ is contained in $B(x',4s_{x'})$ for some $x'\in A'$. Since the disjoint balls have positive measure and $\tau$ is finite, $A'$ is countable. The balls $B(x,4s_x)$ with $x\in A'$ cover $A$, their diameters are at most $8s_x\le8\delta$, and
\[
\sum_{x\in A'}(8s_x)^3=512\sum_{x\in A'}s_x^3\le\frac{512}a\sum_{x\in A'}\tau(B(x,s_x))\le\frac{512}a\,\tau(\mathcal X).
\]
We let $\delta$ tend to zero.
\end{proof}

\begin{proposition}\label{density}
Let $\mu$ be a finite Borel measure on $\Hei$, and let $0\le\kappa<\infty$ be such that $\mu(S)\le\kappa\,\Hd^3(S)$ for all $S\subset\Hei$. Let $g\colon\Hei\to[-1,1]$ be a Borel function. Then the following holds for almost every $p$ for $\mu$.
\begin{enumerate}
\item There is a constant $M\ge0$ such that $\mu(B(p,s))\le Ms^3$ for all sufficiently small $s>0$.
\item For every $\eps>0$ we have
\[
\int_{B(p,s)}|g-g(p)|\,d\mu\le\eps s^3
\]
for all sufficiently small $s>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $A$ be the set of points where (i) does not hold, and let $n\ge1$. By Lemma~\ref{cover} with $a=512n$ we have $\Hd^3(A)\le\mu(\Hei)/n$. Hence $\Hd^3(A)=0$ and $\mu(A)=0$.

(ii) In (i) we can take $M$ to be an integer, and it suffices to consider the numbers $\eps=1/(k+1)$ with integers $k\ge0$. Since there are only countably many pairs of such $\eps$ and $M$, it suffices to show the following for each of them. Let $A$ be the set of points $p$ such that $\mu(B(p,s))\le Ms^3$ for all sufficiently small $s$, and such that the inequality in (ii) is false for arbitrarily small $s$. Then $\mu(A)=0$.

Let $c=\eps/(3(M+1))$, let $\eta=1/(n+1)$ for an integer $n\ge0$, and let $h$ be a bounded continuous function with $\int|g-h|\,d\mu\le\eta$. Let $p\in A$ be a point with $|g(p)-h(p)|<c$. If $s$ is small, then $|h-h(p)|<c$ on $B(p,s)$, so $|g-g(p)|\le|g-h|+2c$ there. Since $2cM\le\frac23\eps$, we get
\[
\int_{B(p,s)}|g-g(p)|\,d\mu\le\int_{B(p,s)}|g-h|\,d\mu+\tfrac23\eps s^3
\]
for small $s$. The left-hand side is larger than $\eps s^3$ for arbitrarily small $s$. So for these $s$ the measure $\tau=|g-h|\,\mu$ satisfies $\tau(B(p,s))>\frac\eps3s^3$. Let $A_1$ be the set of all points $p\in\Hei$ that have this property for arbitrarily small $s$. By Lemma~\ref{cover} for $\tau$ and $a=\frac\eps3$, the set $A_1$ has $\Hd^3$-measure at most $1536\,\eta/\eps$, and hence $\mu$-measure at most $1536\,\kappa\eta/\eps$. The points with $|g-h|\ge c$ form a set of $\mu$-measure at most $\eta/c$. Hence $\mu(A)\le(1536\,\kappa/\eps+1/c)\,\eta$, and we let $n$ tend to infinity.
\end{proof}

\section{The blow-up}\label{sec:blowup}

\subsection{Limits along an ultrafilter}
We fix an ultrafilter $\mathcal U$ on the natural numbers, and we write $\lim_{\mathcal U}$ for limits along $\mathcal U$. In Section~\ref{sec:endpoint} it will be non-principal. Every sequence in a compact space has a limit along $\mathcal U$. We say that a property holds for $\mathcal U$-almost all $k$ if the set of these $k$ belongs to $\mathcal U$.

\begin{lemma}\label{limits}
Let $\mu_k$, for $k\ge0$, be Borel measures on $\R^3$ that are finite on compact sets. Suppose that for every compact set $K$ there is a constant $C_K$ with $\mu_k(K)\le C_K$ for $\mathcal U$-almost all $k$.
\begin{enumerate}
\item There is a regular Borel measure $\mu_\infty$ on $\R^3$ with $\lim_{\mathcal U}\int f\,d\mu_k=\int f\,d\mu_\infty$ for all $f\in C_c(\R^3)$.
\item Let $K$ be compact and $c\ge0$. If for every open set $W\supset K$ we have $\mu_k(W)\ge c$ for $\mathcal U$-almost all $k$, then $\mu_\infty(K)\ge c$.
\item Let $E_k\subset\R^3$ be Borel sets. Then there is a Borel function $u\colon\R^3\to[0,1]$ with $\lim_{\mathcal U}\int_{E_k}f=\int uf$ for all $f\in C_c(\R^3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $f\in C_c(\R^3)$. The numbers $\int f\,d\mu_k$ lie in a compact interval for $\mathcal U$-almost all $k$, so they have a limit along $\mathcal U$. The limit is a positive linear functional of $f$, and the claim is the Riesz--Markov--Kakutani theorem.

(ii) Since $\mu_\infty$ is outer regular, it suffices to show $\mu_\infty(W)\ge c$ for every open set $W\supset K$. Let $W'\supset K$ be open with compact closure in $W$, and let $f\in C_c(\R^3)$ have values in $[0,1]$, support in $W$, and the value $1$ on $W'$. For $\mathcal U$-almost all $k$ we have $c\le\mu_k(W')\le\int f\,d\mu_k$. So $c\le\int f\,d\mu_\infty\le\mu_\infty(W)$.

(iii) The restrictions of $\Leb^3$ to the sets $E_k$ satisfy the hypothesis with $C_K=\Leb^3(K)$. Let $\lambda$ be their limit in (i). If $K$ is a compact subset of an open set $U$, and $f\in C_c(\R^3)$ has values in $[0,1]$, support in $U$, and the value $1$ on $K$, then $\lambda(K)\le\int f\,d\lambda\le\Leb^3(U)$. By regularity $\lambda(U)\le\Leb^3(U)$ for all open $U$, and $\lambda\le\Leb^3$. So $\lambda$ has a density with respect to $\Leb^3$ that is at most $1$ almost everywhere, and we can choose a density $u$ with values in $[0,1]$.
\end{proof}

\begin{lemma}\label{arzela}
Let $\mathcal D$ be a compact metric space, let $\mathcal Y$ be a metric space whose closed balls are compact, and let $\alpha>0$. Let $L\ge0$, and let $g_k\colon\mathcal D\to\mathcal Y$ be $\alpha$-H\"older maps with constant $L$ that all have the same value at one point. Then there is a map $g_\infty\colon\mathcal D\to\mathcal Y$ that is $\alpha$-H\"older with constant $L$, such that for every $\eps>0$ and $\mathcal U$-almost all $k$ the distance of $g_k(v)$ and $g_\infty(v)$ is less than $\eps$ for all $v\in\mathcal D$.
\end{lemma}

\begin{proof}
For each $v$ the points $g_k(v)$ lie in one closed ball, which is compact. Let $g_\infty(v)$ be their limit along $\mathcal U$. The H\"older bound passes to the limit. Let $\delta=(\eps/(3(L+1)))^{1/\alpha}$. Points at distance less than $\delta$ have images at distance at most $L\delta^\alpha<\eps/3$ under all maps $g_k$ and $g_\infty$. We cover $\mathcal D$ by finitely many open balls of radius $\delta$. For $\mathcal U$-almost all $k$, the values of $g_k$ and $g_\infty$ at all centres have distance less than $\eps/3$, and the claim follows from the triangle inequality.
\end{proof}

\subsection{Rescaling at a point}
For $p\in\Hei$ and $r>0$ let
\[
\phi_{p,r}(x)=\delta_{1/r}(p^{-1}x).
\]
This is a homeomorphism of $\Hei$ with inverse $y\mapsto p\,\delta_r(y)$. By the invariance and homogeneity of $\dc$ it divides $\dc$ by $r$, and since it sends $p$ to $e$, it maps $B(p,Rr)$ to $B(e,R)$ for $R\ge0$.

\begin{proposition}\label{blowup}
Let $E\subset\Hei$ be a Borel set, $\mu$ a finite Borel measure on $\Hei$, and $N_1,N_2\colon\Hei\to[-1,1]$ Borel functions such that \eqref{gauss} holds for all test functions $\varphi$. Let $p\in\Hei$ and $M\ge0$ be such that
\begin{enumerate}
\item $\mu(B(p,s))\le Ms^3$ for all sufficiently small $s>0$, and
\item for $i=1,2$ and every $\eps>0$ we have $\int_{B(p,s)}|N_i-N_i(p)|\,d\mu\le\eps s^3$ for all sufficiently small $s>0$.
\end{enumerate}
Let $\nu=(N_1(p),N_2(p))$, and suppose that $\nu\ne0$. Let $r_k>0$ be numbers with $\lim_{\mathcal U}r_k=0$, and let $\mu_k=r_k^{-3}(\phi_{p,r_k})_*\mu$. Then the measures $\mu_k$ satisfy the hypothesis of Lemma~\ref{limits}. Let $\mu_\infty$ be their limit in Lemma~\textup{\ref{limits}(i)}. There is a Borel function $u\colon\R^3\to[0,1]$ such that, for all test functions $\psi$,
\begin{equation}\label{limiteq}
-\int u\,Z\psi=|\nu|^2\int\psi\,d\mu_\infty\qquad\text{and}\qquad\int u\,Z'\psi=0,
\end{equation}
where $Z=\nu_1X+\nu_2Y$ and $Z'=-\nu_2X+\nu_1Y$, and $|\nu|^2=\nu_1^2+\nu_2^2$.
\end{proposition}

\begin{proof}
Let $R>0$. Since $\lim_{\mathcal U}Rr_k=0$, we get from (i) that $\mu_k(B(e,R))=r_k^{-3}\mu(B(p,Rr_k))\le MR^3$ for $\mathcal U$-almost all $k$. Every compact set is contained in some ball $B(e,R)$, so the hypothesis of Lemma~\ref{limits} holds. Let $E_k=\phi_{p,r_k}(E)$, and let $u$ be as in Lemma~\ref{limits}(iii).

Let $\psi$ be a test function. By Lemma~\ref{fields}, $X(\psi\circ\phi_{p,r})=r^{-1}(X\psi)\circ\phi_{p,r}$, and $\int F\circ\phi_{p,r}=r^4\int F$ for integrable $F$. So \eqref{gauss} for $\varphi=\psi\circ\phi_{p,r_k}$ becomes, after division by $r_k^3$,
\[
-\int_{E_k}X\psi=\int\psi\,(N_1\circ\phi_{p,r_k}^{-1})\,d\mu_k=N_1(p)\int\psi\,d\mu_k+\int\psi\,\bigl(N_1\circ\phi_{p,r_k}^{-1}-N_1(p)\bigr)\,d\mu_k .
\]
The last integral tends to zero along $\mathcal U$. Indeed, let $R>0$ be such that the support of $\psi$ lies in $B(e,R)$, and let $C'$ be a bound for $|\psi|$. Given $\eta>0$, let $\eps=\eta/(2(C'+1)R^3)$. For $\mathcal U$-almost all $k$, the absolute value of the integral is at most
\[
C'r_k^{-3}\int_{B(p,Rr_k)}|N_1-N_1(p)|\,d\mu\le C'\eps R^3<\eta
\]
by (ii). So we get $-\int u\,X\psi=\nu_1\int\psi\,d\mu_\infty$, and in the same way $-\int u\,Y\psi=\nu_2\int\psi\,d\mu_\infty$. The two equations in \eqref{limiteq} are linear combinations of these.
\end{proof}

\section{The limit measure}\label{sec:limit}

For $\nu=(\nu_1,\nu_2)\in\R^2$ and $y=(y_1,y_2)\in\R^2$ let
\[
\iota(y)=(-\nu_2y_1,\ \nu_1y_1,\ y_2)\in\Hei .
\]
If $\nu\ne0$, then the image of $\iota$ is the vertical plane spanned by the directions of $Z'$ and $\partial_t$. We have $\iota(y)^{-1}\iota(y')=\iota(y'-y)$.

\begin{proposition}\label{plane}
Let $\nu\ne0$, let $u\colon\R^3\to\R$ be locally integrable, and let $\lambda$ be a Borel measure on $\R^3$ that is finite on compact sets. Suppose that
\[
-\int u\,Z\psi=\int\psi\,d\lambda\qquad\text{and}\qquad\int u\,Z'\psi=0
\]
for all test functions $\psi$, with $Z=\nu_1X+\nu_2Y$ and $Z'=-\nu_2X+\nu_1Y$. Let $K\subset\Hei$ be a closed set such that $\Leb^2(\{y\in\R^2:q\,\iota(y)\in K\})=0$ for every $q\in\Hei$. Then $\lambda(K)=0$.
\end{proposition}

\begin{proof}
Let $w'=(-\nu_2,\nu_1,0)$, so that $Z'=D_{w'}$. By Lemma~\ref{invariance}, for every $\ell\in\R$ we have $u(p\cdot\ell w')=u(p)$ for almost every $p$.

\emph{We have $\int u\,\partial_t\psi=0$ for all test functions $\psi$.} First let $\psi\ge0$, let $\ell\in\R$ and $g=\ell w'$. Lemma~\ref{fields}(i) for $w=(\nu_1,\nu_2,0)$ gives
\[
Z(\psi\circ R_g)=(Z\psi)\circ R_g+\ell|\nu|^2(\partial_t\psi)\circ R_g .
\]
Since $R_g$ preserves $\Leb^3$ and $u\circ R_g^{-1}=u$ almost everywhere, we get
\[
0\le\int\psi\circ R_g\,d\lambda=-\int u\,Z(\psi\circ R_g)=-\int u\,Z\psi-\ell|\nu|^2\int u\,\partial_t\psi .
\]
This holds for every $\ell\in\R$, so $\int u\,\partial_t\psi=0$. For a general test function $\psi$ there are a test function $\kappa\ge0$ and a constant $C$ with $\psi+C\kappa\ge0$, and we apply this to $\psi+C\kappa$ and to $\kappa$.

\emph{Invariance of $\lambda$.} By Lemma~\ref{invariance} for $\partial_t$, the function $u$ is also invariant, almost everywhere, under right translation by $(0,0,y_2)$. Since $\iota(y)=(y_1w')\cdot(0,0,y_2)$, and right translations preserve $\Leb^3$, for every $y\in\R^2$ we have $u(p\,\iota(y))=u(p)$ for almost every $p$. Let $\psi$ be a test function. As above, but now with $\int u\,\partial_t\psi=0$,
\[
\int\psi\circ R_{\iota(y)}\,d\lambda=-\int u\,Z(\psi\circ R_{\iota(y)})=-\int u\,Z\psi=\int\psi\,d\lambda .
\]
The map $R_{\iota(y)}$ is a homeomorphism, so the image of $\lambda$ under it is finite on compact sets. Two such measures agree if they give the same integrals of test functions. So $\lambda$ is invariant under $R_{\iota(y)}$.

\emph{Averaging.} Let $Q=[0,1]^2$. By the invariance of $\lambda$ and Tonelli's theorem,
\[
\lambda(K)=\int_Q\lambda(\{q:q\,\iota(y)\in K\})\,dy=\int_{\Hei}\Leb^2(\{y\in Q:q\,\iota(y)\in K\})\,d\lambda(q)=0 .\qedhere
\]
\end{proof}

\section{Images of plane sets}\label{sec:null}

\begin{proposition}\label{null}
Let $A\subset\R^2$ be a bounded Borel set, let $K\ge0$, and let $h=(h_1,h_2)\colon A\to\R^2$ be a map with
\[
|h_1(v)-h_1(w)|\le K|v-w|_\infty^{2/3}\qquad\text{and}\qquad|h_2(v)-h_2(w)|\le K|v-w|_\infty^{4/3}
\]
for all $v,w\in A$. Then $\Leb^2(h(A))=0$.
\end{proposition}

\begin{proof}
Here $\diam$ is the diameter for the maximum norm.

\emph{Two remarks.} If $h_1$ varies by at most $a$ and $h_2$ by at most $b$ on a non-empty set $S\subset A$, then for $v\in S$ the set $h(S)$ lies in the rectangle with centre $h(v)$ and side lengths $2a$ and $2b$, and $\Leb^2(h(S))\le4ab$. Secondly, let $S_0\subset A$, $c>0$ and $\delta>0$ be such that $\Leb^2(h(S))\le c\,(\diam S)^2$ for all non-empty $S\subset S_0$ with $\diam S\le\delta$. Then
\begin{equation}\label{small}
\Leb^2(h(S_0))\le c\,\Leb^2(S_0),
\end{equation}
because $\Leb^2=\Hd^2$ and we may sum over the non-empty intersections of $S_0$ with the sets of a cover.

\emph{Null sets.} Let $S_0\subset A$ be a set with $\Leb^2(S_0)=0$. A non-empty set $S\subset S_0$ of diameter $D\le1$ has $\Leb^2(h(S))\le4(K+1)^2D^{2/3}D^{4/3}=4(K+1)^2D^2$ by the first remark. So $\Leb^2(h(S_0))=0$ by \eqref{small}.

\emph{Density points.} Let $A'$ be the set of points $v\in A$ such that the quotient of $\Leb^2(A\cap B)$ and $\Leb^2(B)$ tends to $1$ for the closed balls $B$ with centre $v$ for the maximum norm, if the radius tends to $0$. By Lebesgue's density theorem, $A\setminus A'$ has measure zero, and so has $h(A\setminus A')$. Let $0<\eta\le1$ and $v\in A'$. Then there is a radius $r_0(v)>0$ such that for $0<r<r_0(v)$ every point $w$ with $|w-v|_\infty\le r$ has distance at most $\eta r$ from some point of $A$. Indeed, we can choose $r_0(v)$ such that for $0<r<r_0(v)$ the closed ball $B$ with centre $v$ and radius $2r$ satisfies $\Leb^2(A\cap B)>(1-\frac14\eta^2)\Leb^2(B)$. If $w$ had no such point of $A$, then the open ball with centre $w$ and radius $\eta r$ would not meet $A$. It lies in $B$ and has area $(2\eta r)^2=\frac14\eta^2\Leb^2(B)$, a contradiction.

\emph{A chain.} Let $K'=K+1$, let $v\in A'$ and $0<r<r_0(v)$, and let $P$ and $P'$ be points of $A$ at distance at most $r$ from $v$. Then
\begin{equation}\label{chain}
|h_2(P')-h_2(P)|\le2\cdot4^{4/3}K'\eta^{1/3}r^{4/3}.
\end{equation}
Indeed, let $m=\lceil1/\eta\rceil$, which is at most $2/\eta$, and let $w_j=P+\frac jm(P'-P)$ for $0\le j\le m$. These points have distance at most $r$ from $v$. Let $a_0=P$ and $a_m=P'$, and for $0<j<m$ let $a_j$ be a point of $A$ with $|a_j-w_j|_\infty\le\eta r$. Since $|w_{j+1}-w_j|_\infty\le2r/m\le2\eta r$, we have $|a_{j+1}-a_j|_\infty\le4\eta r$. We sum over the $m$ steps and get
\[
|h_2(P')-h_2(P)|\le m\,K'(4\eta r)^{4/3}\le\frac2\eta\,K'(4\eta r)^{4/3}=2\cdot4^{4/3}K'\eta^{1/3}r^{4/3}.
\]

\emph{Conclusion.} Let $n\ge0$ be an integer and $\eta=(n+1)^{-3}$, and choose the radii $r_0(v)$ for this $\eta$. For $k\ge1$ let $A_k$ be the set of points $v\in A'$ with $r_0(v)>1/k$. Let $S\subset A_k$ be a non-empty set of diameter $D\le1/k$, and let $v\in S$. If $D=0$, then $\Leb^2(h(S))=0$. If $D>0$, then all points of $S$ have distance at most $D<r_0(v)$ from $v$. So $h_1$ varies by at most $K'D^{2/3}$ on $S$, and $h_2$ varies by at most $2\cdot4^{4/3}K'\eta^{1/3}D^{4/3}$ by \eqref{chain}. By the first remark,
\[
\Leb^2(h(S))\le c\,\eta^{1/3}D^2\qquad\text{with }c=8\cdot4^{4/3}(K+1)^2 .
\]
By \eqref{small}, $\Leb^2(h(A_k))\le c\,\eta^{1/3}\Leb^2(A)$ for every $k$. The sets $h(A_k)$ increase, and their union is $h(A')$. Hence $\Leb^2(h(A'))\le c\,\eta^{1/3}\Leb^2(A)$. This is $\frac c{n+1}\Leb^2(A)$, and $\Leb^2(A)$ is finite. Since $A'$ does not depend on $n$, we let $n$ tend to infinity and get $\Leb^2(h(A'))=0$.
\end{proof}

\begin{proposition}\label{slice}
Let $S\subset\R^2$ be compact, let $L\ge0$, and let $G\colon S\to\Hei$ be a map that is continuous for the usual topology of $\R^3$, with
\[
\dc(G(v),G(w))\le L|v-w|_\infty^{2/3}\qquad\text{for all }v,w\in S .
\]
Let $0\ne\nu\in\R^2$ and $q\in\Hei$. Then $\Leb^2(\{y\in\R^2:q\,\iota(y)\in G(S)\})=0$.
\end{proposition}

\begin{proof}
Let $P(v)=q^{-1}G(v)=(P_1(v),P_2(v),P_3(v))$, and let $A=\{v\in S:\nu_1P_1(v)+\nu_2P_2(v)=0\}$. Since $G$ is continuous and $S$ is compact, $A$ is closed and bounded. For $v\in A$ we have $P(v)=\iota(h(v))$ with
\[
h(v)=\Bigl(\frac{-\nu_2P_1(v)+\nu_1P_2(v)}{|\nu|^2},\ P_3(v)\Bigr).
\]
Conversely, if $q\,\iota(y)=G(v)$ with $v\in S$, then $P(v)=\iota(y)$, so $v\in A$ and $y=h(v)$. So the set in the claim is $h(A)$.

If $d\ge0$ and $\dc(p,p')\le d$, then the coordinates of $p^{-1}p'$ have absolute values at most $2d$, $2d$ and $2d^2$. This follows from \eqref{box} for all $r>d$, if we let $r$ tend to $d$. Let $v,w\in A$. We have $P(w)^{-1}P(v)=\iota(h(v)-h(w))$ and $\dc(P(w),P(v))\le d$ with $d=L|v-w|_\infty^{2/3}$. Hence
\[
\max(|\nu_1|,|\nu_2|)\,|h_1(v)-h_1(w)|\le2d\qquad\text{and}\qquad|h_2(v)-h_2(w)|\le2d^2=2L^2|v-w|_\infty^{4/3}.
\]
So $h$ satisfies the hypothesis of Proposition~\ref{null} with $K=\max\bigl(2L/\max(|\nu_1|,|\nu_2|),\,2L^2\bigr)$.
\end{proof}

\section{Proof of the endpoint theorem}\label{sec:endpoint}

A \emph{face} consists of a compact set $Q\subset\R^2$, a number $\delta>0$ and a map $G\colon\R^2\to\Hei$ that is injective on $Q$ and $\frac23$-H\"older with some constant $L\ge0$, for the maximum norm and $\dc$, on the set of points at distance at most $\delta$ from $Q$. In this section $B(x,s)$ is the closed ball for the maximum norm if $x\in\R^2$.

\begin{lemma}\label{choice}
Let $\tau$ be a finite Borel measure on $\R^3$, and let $\mathcal Z\subset\R^3$ be a set with $\tau(\mathcal Z)=0$. Let $Q\subset\R^2$ be compact, and let $G\colon Q\to\R^3$ be continuous and injective with $\tau(G(Q))>0$. Then there are a point $x\in Q$ with $G(x)\notin\mathcal Z$ and a constant $C'>0$ such that
\[
s^2\le C'\,\tau\bigl(G(Q\cap B(x,s))\bigr)
\]
for all sufficiently small $s>0$.
\end{lemma}

\begin{proof}
Since $G$ is continuous and injective on the compact set $Q$, it is a homeomorphism from $Q$ onto its compact image. So $\tau'(S)=\tau(G(Q\cap S))$ for Borel sets $S\subset\R^2$ defines a finite Borel measure, and it is not zero. By Besicovitch's differentiation theorem, the quotients $\Leb^2(B(x,s))/\tau'(B(x,s))$ converge to a finite limit for $s\to0$, for almost every $x$ for $\tau'$. The formula $\tau'(S)=\tau(G(Q\cap S))$ also holds for the outer measures of arbitrary sets $S$, so the set of points $x\in Q$ with $G(x)\in\mathcal Z$ has measure at most $\tau(\mathcal Z)=0$ for $\tau'$. So there is a point $x\in Q$ with $G(x)\notin\mathcal Z$ where the limit exists and is finite. Let $C'$ be this limit plus $1$. For small $s$ the quotient is less than $C'$, and its numerator is positive, so the denominator is positive too. Hence $s^2\le(2s)^2=\Leb^2(B(x,s))\le C'\,\tau'(B(x,s))$ for small $s$.
\end{proof}

\begin{proposition}\label{contradiction}
Let $E$, $\mu$, $N_1$, $N_2$, $p$ and $M$ satisfy the hypotheses of Proposition~\textup{\ref{blowup}} up to and including \textup{(ii)}, with $|N_1(p)|+|N_2(p)|=1$. Let $Q,\delta,G$ be a face and $x\in Q$ a point with $G(x)=p$. Then there is no constant $C'>0$ such that $s^2\le C'\mu(G(Q\cap B(x,s)))$ for all sufficiently small $s>0$.
\end{proposition}

\begin{proof}
Suppose that there is such a constant. Let $b>0$ be such that the inequality holds for $0<s<b$, and let $c=\frac12\min(b,\delta)$. For $k\ge0$ let
\[
s_k=\frac c{k+1}\qquad\text{and}\qquad r_k=s_k^{2/3},\qquad\text{so that }r_k^3=s_k^2 .
\]
These numbers converge to $0$. We take a non-principal ultrafilter $\mathcal U$, and so $\lim_{\mathcal U}r_k=0$. Let $\nu=(N_1(p),N_2(p))$. We have $\nu\ne0$ since $|N_1(p)|+|N_2(p)|=1$. Let $\mu_k$, $\mu_\infty$ and $u$ be as in Proposition~\ref{blowup}.

\emph{The rescaled faces.} Let $S=\{v\in\R^2:|v|_\infty\le1\}$, and let $g_k\colon S\to\Hei$ be given by $g_k(v)=\phi_{p,r_k}(G(x+s_kv))$. Since $s_k\le\delta$, the points $x+s_kv$ lie in the set where $G$ is $\frac23$-H\"older. Let $L$ be the constant. Then
\[
\dc(g_k(v),g_k(w))\le r_k^{-1}L\,(s_k|v-w|_\infty)^{2/3}=L\,|v-w|_\infty^{2/3},
\]
and $g_k(0)=e$. Since closed balls for $\dc$ are compact, Lemma~\ref{arzela} gives a map $g_\infty\colon S\to\Hei$ that is $\frac23$-H\"older with constant $L$. Let $K=g_\infty(S)$, which is a compact set.

\emph{We have $\mu_\infty(K)\ge1/C'$.} Let $W\supset K$ be open. Since $K$ is compact, there is $\eps>0$ such that $W$ contains all points at distance less than $\eps$ from $K$ for $\dc$. By Lemma~\ref{arzela}, $g_k(S)\subset W$ for $\mathcal U$-almost all $k$. Since $\phi_{p,r_k}(G(x+s_kv))=g_k(v)$, the map $\phi_{p,r_k}$ sends $G(Q\cap B(x,s_k))$ into $W$, and
\[
\mu_k(W)\ge r_k^{-3}\mu\bigl(G(Q\cap B(x,s_k))\bigr)\ge\frac{r_k^{-3}s_k^2}{C'}=\frac1{C'} .
\]
So the claim follows from Lemma~\ref{limits}(ii).

\emph{We have $\mu_\infty(K)=0$.} By Lemma~\ref{metrics}(v), $g_\infty$ is continuous for the usual topology of $\R^3$. By Proposition~\ref{slice} for $g_\infty$, the set $\{y:q\,\iota(y)\in K\}$ has area zero for every $q\in\Hei$. By \eqref{limiteq}, Proposition~\ref{plane} applies to $u$ and $\lambda=|\nu|^2\mu_\infty$. So $|\nu|^2\mu_\infty(K)=0$ with $|\nu|^2>0$. This is a contradiction.
\end{proof}

\begin{proposition}\label{faces}
Let $E\subset\Hei$ be non-empty, open and bounded for the maximum norm. Then there are no finitely many faces $Q_i,\delta_i,G_i$ with $\partial E\subset\bigcup_iG_i(Q_i)$.
\end{proposition}

\begin{proof}
Suppose that there are such faces, and let $L_i$ be the H\"older constant of $G_i$. Since $\frac23\cdot3=2$, we have $\Hd^3(G_i(Q_i))\le L_i^3\,\Hd^2(Q_i)<\infty$. So $\Hd^3(\partial E)<\infty$. Let $C$ be the constant of Lemma~\ref{perbound} for $E$, and let $\mu$, $N_1$ and $N_2$ be as in Lemma~\ref{normal}. By the last claim of this lemma, $\mu(S)\le8C\,\Hd^3(S\cap\partial E)$ for all $S\subset\Hei$. In particular, the complement of $\bigcup_iG_i(Q_i)$ has measure zero for $\mu$. Since $\mu\ne0$ by Lemma~\ref{nonzero}, there is an index $i$ with $\mu(G_i(Q_i))>0$.

Call a point $p$ good if $|N_1(p)|+|N_2(p)|=1$ and there is a number $M\ge0$ with the properties (i) and (ii) of Proposition~\ref{blowup}. Let $\mathcal Z$ be the set of points that are not good. By Proposition~\ref{density} for $\kappa=8C$ and $g=N_1,N_2$, and by Lemma~\ref{normal}, $\mathcal Z$ has measure zero for $\mu$. By Lemma~\ref{metrics}(v), $G_i$ is continuous on $Q_i$ for the usual topology of $\R^3$. By Lemma~\ref{choice} for $\tau=\mu$ there are a point $x\in Q_i$ with $G_i(x)\notin\mathcal Z$ and a constant $C'$ with $s^2\le C'\mu(G_i(Q_i\cap B(x,s)))$ for small $s$. This is not possible by Proposition~\ref{contradiction} with $p=G_i(x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{endpoint}]
Suppose that $f\colon U\to V$ is such a homeomorphism. Let $x_0\in U$, and let $R>0$ and $C\ge0$ be such that the open Euclidean ball with centre $x_0$ and radius $R$ is contained in $U$ and $f$ is $\frac23$-H\"older on it with constant $C$. Let $a=R/5$. Two points of $\R^3$ whose coordinates differ by at most $b$ have Euclidean distance at most $2b$. So the points whose coordinates differ by at most $2a$ from those of $x_0$ lie in this ball.

Let $E$ be the image under $f$ of the open cube with centre $x_0$ and side length $2a$. Then $E$ is non-empty, and it is open in $V$ and so in $\Hei$. It is bounded, since the image of the closed cube is compact. For $i\in\{1,2,3\}$ and a sign, let $F\colon\R^2\to\R^3$ be the map such that the coordinate $i$ of $F(v)$ is the one of $x_0$ plus or minus $a$, and the other two are those of $x_0$ plus $v_1$ and $v_2$. Let $Q=[-a,a]^2$ and $\delta=a$. If $v$ has distance at most $a$ from $Q$, then $|v|_\infty\le2a$, and $F(v)$ lies in the ball above. Let $G(v)=f(F(v))$ if $F(v)\in U$, and $G(v)=e$ otherwise. Since $|F(v)-F(w)|\le2|v-w|_\infty$, and $2^{2/3}\le2$, the map $G$ is $\frac23$-H\"older with constant $2C$ on the set of points at distance at most $a$ from $Q$. It is injective on $Q$, since $f$ and $F$ are injective. So we get six faces.

The image of the closed cube is compact and contains $E$, so it contains the closure of $E$. Since $E$ is open, a point of $\partial E$ does not lie in $E$. So it is the image of a point of the closed cube that does not lie in the open cube. Such a point lies in one of the six sets $F(Q)$. Hence $\partial E$ is contained in the union of the images of the six faces. This contradicts Proposition~\ref{faces}.
\end{proof}

\section{Proof of the main theorem}\label{sec:both}

\begin{proof}[Proof of Theorem~\ref{main}]
If $0<\alpha<\frac23$, then there is a homeomorphism $F$ as in (i) by Theorem~\ref{existence}. A homeomorphism as in (i) is also one as in (ii), with $U=\R^3$ and $V=\Hei$: it is $\alpha$-H\"older on the ball with radius $1$ around every point.

Now let $\alpha\ge\frac23$, and suppose that there is a homeomorphism $f\colon U\to V$ as in (ii). Let $x\in U$, and let $f$ be $\alpha$-H\"older on a neighbourhood $N$ of $x$ in $U$ with constant $C$. Points $p,q\in N$ at distance less than $1$ from $x$ satisfy $|p-q|\le2$, and so
\[
\dc(f(p),f(q))\le C|p-q|^{\alpha}\le2^{\alpha-2/3}C\,|p-q|^{2/3}.
\]
So $f$ is $\frac23$-H\"older near every point of $U$. This is not possible by Theorem~\ref{endpoint}. Hence there is no homeomorphism as in (ii), and therefore none as in (i).
\end{proof}

\section{The formalization}\label{sec:lean}

Theorem~\ref{main} is formalized in Lean~4 \cite{Lean4}, version 4.37.0, with Mathlib \cite{Mathlib} and Tau Ceti \cite{TauCeti}, both at their versions for this release of Lean. The definitions and the statement are as follows.

\begin{Verbatim}[fontsize=\footnotesize]
/-- The first Heisenberg group in exponential coordinates. -/
@[ext]
structure H where
  x : ℝ
  y : ℝ
  t : ℝ

/-- The product `(x, y, t)(x', y', t') = (x + x', y + y', t + t' + (x y' - y x') / 2)`. -/
noncomputable instance : Mul H :=
  ⟨fun p q ↦ ⟨p.x + q.x, p.y + q.y, p.t + q.t + (p.x * q.y - p.y * q.x) / 2⟩⟩

/-- An absolutely continuous horizontal curve on [0, 1]. -/
def Horizontal (γ : ℝ → H) : Prop :=
  AbsolutelyContinuousOnInterval (H.x ∘ γ) 0 1 ∧
  AbsolutelyContinuousOnInterval (H.y ∘ γ) 0 1 ∧
  AbsolutelyContinuousOnInterval (H.t ∘ γ) 0 1 ∧
  ∀ᵐ s ∂(volume.restrict (Set.Icc (0 : ℝ) 1)),
    deriv (H.t ∘ γ) s =
      ((γ s).x * deriv (H.y ∘ γ) s - (γ s).y * deriv (H.x ∘ γ) s) / 2

/-- The integral of the horizontal speed on [0, 1]. -/
noncomputable def horizontalLength (γ : ℝ → H) : ℝ≥0∞ :=
  ∫⁻ s in Set.Icc (0 : ℝ) 1,
    ENNReal.ofReal (Real.sqrt ((deriv (H.x ∘ γ) s) ^ 2 + (deriv (H.y ∘ γ) s) ^ 2))

/-- The Carnot–Carathéodory distance: the infimum of lengths of horizontal curves from `p`
to `q`. It is left-invariant. -/
noncomputable def ccEDist (p q : H) : ℝ≥0∞ :=
  sInf {L : ℝ≥0∞ | ∃ γ : ℝ → H,
    γ 0 = p ∧ γ 1 = q ∧ Horizontal γ ∧ horizontalLength γ = L}

/-- For the Carnot–Carathéodory metric on the Heisenberg group and every exponent `α > 0`, there
is a homeomorphism from `ℝ³` onto the group that is `α`-Hölder on every bounded set if and only if
`α < 2/3`. There is a homeomorphism from a nonempty open subset of `ℝ³` onto an open subset of
the group that is `α`-Hölder near every point if and only if `α < 2/3`. -/
theorem exists_holder_homeomorph_iff_lt_two_thirds :
    ∃ _ : MetricSpace H, (∀ p q : H, edist p q = ccEDist p q) ∧
      ∀ α : ℝ≥0, 0 < α →
        ((∃ F : EuclideanSpace ℝ (Fin 3) ≃ₜ H,
            ∀ B : Set (EuclideanSpace ℝ (Fin 3)), Bornology.IsBounded B →
              ∃ C : ℝ≥0, HolderOnWith C α F B) ↔ α < 2 / 3) ∧
        ((∃ U : Set (EuclideanSpace ℝ (Fin 3)), U.Nonempty ∧ IsOpen U ∧
            ∃ V : Set H, IsOpen V ∧
              ∃ f : U ≃ₜ V, ∀ x : U, ∃ N ∈ 𝓝 x, ∃ C : ℝ≥0, HolderOnWith C α f N) ↔
          α < 2 / 3)
\end{Verbatim}

The first line of the theorem says that \texttt{ccEDist} is the distance of a metric on \texttt{H}, and the topology on \texttt{H} is the one of that metric. The symbol \texttt{≃ₜ} stands for homeomorphisms, and \texttt{𝓝 x} for the neighbourhoods of \texttt{x}. The type \texttt{ℝ≥0} consists of the nonnegative real numbers, and \texttt{HolderOnWith C α F B} says that $\dc(F(p),F(q))\le C|p-q|^\alpha$ for all $p,q\in B$. The two equivalences are parts (i) and (ii) of Theorem~\ref{main}. According to the command \texttt{\#print axioms}, the proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Nothing else is assumed. No published theorem is taken as a hypothesis, and the proof does not use Gromov's bound. The theorem is in the file \texttt{MainTheorem.lean} of the folder \texttt{HolderHeisenberg}. In the same folder, Theorem~\ref{existence} and Theorem~\ref{endpoint} are
\begin{itemize}[label=--,leftmargin=2.7em,nosep]\small\raggedright
\item \nolinkurl{exists_holder_homeomorph_of_lt_two_thirds} in \nolinkurl{MainTwoThirds.lean}, and
\item \nolinkurl{not_exists_locally_holder_homeomorph_at_two_thirds} in \nolinkurl{Endpoint/Main.lean}.
\end{itemize}

The formal proof follows the proof in this paper. Google DeepMind has published a Lean formalization of the paper \cite{HS} of Haj\l asz and Schikorra. It uses the Kor\'anyi metric on the Heisenberg groups $\Hei^n$ and other coordinates. For $m\ge n+1$, it contains the following theorems in the namespace \texttt{Papers.arxiv\_2303\_12960}.
\begin{itemize}[label=--,leftmargin=2.7em,nosep]\small\raggedright
\item \href{https://github.com/google-deepmind/formal-papers-2023/blob/b88130070ffb844bc77a5c0ce553e87c8954dea7/arxiv/2303.12960/Papers/arxiv_2303_12960/NonEmbedding.lean\#L808}{\nolinkurl{not_exists_littleHolder_sphere_embedding}}: no map from the closed unit ball in $\R^m$ to $\Hei^n$ that satisfies the little H\"older condition with exponent $\frac{n+1}{n+2}$ restricts to a topological embedding of the boundary sphere.
\item \href{https://github.com/google-deepmind/formal-papers-2023/blob/b88130070ffb844bc77a5c0ce553e87c8954dea7/arxiv/2303.12960/Papers/arxiv_2303_12960/NonEmbedding.lean\#L870}{\nolinkurl{gromov_non_embedding}}: a $\gamma$-H\"older embedding of $\R^m$ into $\Hei^n$ has $\gamma\le\frac{n+1}{n+2}$.
\end{itemize}
We have not built that formalization, and our proof does not use it. The deduction of the theorem on embeddings of the plane in the introduction, by restriction, is not formalized.

The proof of Theorem~\ref{existence} uses theorems of Tau Ceti about covering maps, flows and contact forms. Each name below links to the theorem at commit \texttt{8da081f} of Tau Ceti.
\begin{itemize}[leftmargin=1.5em]
\item[] Lemma~\ref{covering}: a proper local homeomorphism is a covering map, and a covering map from a path-connected space to a simply connected space is a homeomorphism.
\begin{itemize}[label=--,leftmargin=1.2em,nosep]\small\raggedright
\item \tc{Topology/Covering/Proper.lean}{93}{IsLocalHomeomorph.isCoveringMap_of_isProperMap}
\item \tc{Topology/Covering/SimplyConnected.lean}{60}{IsCoveringMap.isHomeomorph}
\end{itemize}
\item[] Lemma~\ref{complete}: a vector field along which a proper function changes at a bounded rate is complete.
\begin{itemize}[label=--,leftmargin=1.2em,nosep]\small\raggedright
\item \tc{Geometry/Manifold/Flow/Complete.lean}{255}{TauCeti.isCompleteVectorField_of_isProperMap_of_abs_mvfderiv_le}
\end{itemize}
\item[] Lemma~\ref{gray}: Gray's vector field and equation, the flow of a time-dependent vector field, and its effect on a family of forms.
\begin{itemize}[label=--,leftmargin=1.2em,nosep]\small\raggedright
\item \tc{Geometry/Contact/Gray.lean}{208}{TauCeti.SmoothForm.mpullback_prodMk_mlieDerivForm_add_mlieDerivForm_grayVectorField}
\item \tc{Geometry/Contact/Gray.lean}{256}{TauCeti.SmoothForm.grayVectorField_eq_zero}
\item \tc{Geometry/Contact/Gray.lean}{277}{TauCeti.SmoothForm.mfderiv_grayVectorField_mpullback_prodMap}
\item \tc{Geometry/Contact/Gray.lean}{378}{TauCeti.SmoothForm.contMDiff_grayVectorField}
\item \tc{Geometry/Contact/Gray.lean}{385}{TauCeti.SmoothForm.contMDiff_grayRate}
\item \tc{Geometry/Manifold/Flow/TimeDependent/Complete.lean}{337}{TauCeti.timeDependentFlowDiffeomorph}
\item \tc{Geometry/Manifold/Flow/TimeDependent/Related.lean}{96}{MDifferentiable.apply_timeDependentFlowOf}
\item \tc{Geometry/Manifold/DifferentialForm/Flow/Family.lean}{719}{TauCeti.mpullback_timeDependentFlowOf_mpullback_prodMk_apply_eq_exp_integral_smul}
\end{itemize}
\item[] Lemma~\ref{reeb}: the Reeb field and its flow.
\begin{itemize}[label=--,leftmargin=1.2em,nosep]\small\raggedright
\item \tc{Geometry/Contact/Pullback.lean}{250}{TauCeti.SmoothForm.mfderiv_reebVectorField_of_mpullback_eventuallyEq}
\item \tc{Geometry/Contact/Flat.lean}{354}{TauCeti.SmoothForm.IsContactForm.contMDiff_reebVectorField}
\item \tc{Geometry/Contact/Flow.lean}{588}{TauCeti.SmoothForm.IsContactForm.reebFlow_eq_of_isMIntegralCurve}
\item \tc{Geometry/Contact/Flow.lean}{595}{TauCeti.SmoothForm.IsContactForm.contMDiff_reebFlow_uncurry}
\item \tc{Geometry/Contact/Flow.lean}{605}{TauCeti.SmoothForm.IsContactForm.mpullback_reebFlow_apply}
\end{itemize}
\end{itemize}
Tau Ceti states Gray's theorem for compact manifolds. On $\R^3$ we show that Gray's vector field has at most linear growth, so that its flow is defined for all times, and then we use the theorems above.

\end{document}